\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,booktabs}
\usepackage[textwidth=143mm,textheight=222mm,centering,headheight=16pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{microtype,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{19,45,73}
\definecolor{pine}{RGB}{0,89,79}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=pine,urlcolor=pine,
pdftitle={Recovering determinants from moving slices and filtered tensor representations},
pdfauthor={},pdfcreator={LaTeX},pdfsubject={Polynomial-time reductions for tensor isomorphism over finite fields},bookmarksnumbered=true}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\im}{\operatorname{im}}

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\kk}{\mathbb F}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\title{\color{ink}\bfseries Recovering determinants from moving slices and filtered tensor representations}
\author{}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $hA(v)=B(fv)g$ compare two linear spaces of matrices with an allowed change of slice coordinates. We give deterministic polynomial-time many-one reductions of joint determinant tests on $f,g,h$ to ordinary three-tensor isomorphism over the same finite field. For each successive quotient of the input and output flags of the pencil, it suffices to have a moving tuple of slices from an invariant family with a bounded-dimensional image of its ordered endomorphism algebra on that quotient. The tuples can come from polynomial lists of parametrizations in boundedly many variables. They may differ between quotients. The full endomorphism algebras may have unbounded radical length and dimension.

The construction uses spaces of polynomial functions on auxiliary families of matrices and an induced filtration of the label space. We give unmarked examples at every side at least $192$ with only singular contractions and scalar pair adjoints. We also give product tests using Pfaffians and, in characteristic two, a perpendicular filtration of the partial diagonal. The latter includes a reduction from graph isomorphism at prime sides with linear corank. The unrestricted reduction from special-linear to ordinary tensor isomorphism remains open.
\end{abstract}
\tableofcontents

\section[The problem]{Which determinants can occur together?}\label{sec:intro}

Suppose that two lists of matrices agree up to row operations, column operations and a change of basis of their spans. Can the three changes all be chosen to have determinant one? Even knowing one comparison, and even knowing each of the three sets of possible determinants, can leave the question unanswered. The determinants have to occur together.

Here is the simplest instance. On a triple of lines compare the forms $xyz$ and $cxyz$ with $c\ne0$. Every value in the multiplicative group occurs separately on each line. The product has to be $c^{-1}$. This constraint survives in much larger examples in which there is no preferred way of finding the separate changes of basis.

Let $k=\kk_q$ be an explicitly presented finite field. Write a three-tensor as a linear map
\[
 A: V\longrightarrow\Hom_k(X,Y).
\]
By a comparison from $A$ to $B$ we mean a triple of invertible maps $f,g,h$ between the corresponding spaces such that
\begin{equation}\label{eq:pencil}
 hA(v)=B(fv)g\qquad(v\in V).
\end{equation}
When we use trilinear forms on $V,X,Y^*$ the maps are $f,g,h^{-t}$. In these coordinates the determinant product is
\begin{equation}\label{eq:product}
 Z=\det f\det g/\det h.
\end{equation}
The two conventions yield the same determinant-one problem.

\paragraph{Decision model.}
All input and output spaces have coordinates. The field is given by its prime and a defining irreducible polynomial, or equivalent explicit arithmetic. Complexity is in the dense bit length $N$, including dimensions, field data, all specified auxiliary data and the coefficients of the tensors. The bounds are uniform when the prime grows. We allow signed binary exponents. A monomial prescription, for instance, is
\[
  (\det f)^u(\det g)^v(\det h)^w=\lambda,\qquad
  (u,v,w)\in\mathbb Z^3,\quad \lambda\in k^\times.
\]
Lists of prescriptions are interpreted conjunctively on one and the same triple. A reduction in this paper outputs a pair of ordinary three-tensors over $k$. The answer is yes precisely when some triple for that pair exists with no additional conditions on its determinants. There is no query for a witness or for a stabilizer.

\paragraph{Where a determinant can be read.}
For any isomorphism $a:D\to D'$ the top exterior power carries its determinant. Implementing the exterior product from degree one up to the top degree can cost $2^{\dim D}$ coordinates. A flag whose jumps all have logarithmic size avoids that cost. We allow jumps of arbitrary size. The useful dimension in the main theorem is the dimension of a space of possible operators on a jump, measured after some slice equations have been imposed. This can be small even if the jump and the algebra of operators before projection are both large.

\subsection{Results and proof map}

A matched flag means an ordered chain of subspaces carried to the indicated target chain. A matched subspace of labels need only be carried as a subspace. It comes with no prescribed movement on a basis. Such structures can either be supplied as part of the comparison problem or recovered from the original data. In an application on unmarked tensors we must prove that every comparison respects the structures used. In particular, an arbitrarily chosen set of convenient source slices does not in general define a matched subspace.

For a subspace $W\subset V$, consider the ordered endomorphism algebra
\begin{equation}\label{eq:rw}
 R_W=\{(u,v)\in\End(X)\times\End(Y):
              vA(s)=A(s)u\text{ for every }s\in W\}.
\end{equation}
The adjective ordered refers to the identity on the labels in this equation. The actual comparison is free to change the labels. Computation of $R_W$ takes only linear equations on a basis of $W$.

\begin{thm}[Small semisimple quotient]\label{th:first}
Fix $w,b$. Suppose a matched $W$ has dimension at most $w$ and
$\dim_k(R_W/\rad R_W)\le b$, where $\rad$ denotes the Jacobson radical. A list of monomial prescriptions in \eqref{eq:pencil} reduces in deterministic polynomial time to one ordinary tensor comparison. Neither the radical dimension nor the nilpotence index of the radical needs to be bounded. The map $A$ may have a kernel.
\end{thm}

A more general statement, Theorem~\ref{th:layers}, uses flags on $X,Y$ and permits each quotient to use its own $W$. One bounds the dimension of the action on that quotient alone. Theorem~\ref{th:moving} further permits tuples of labels with a parametrized set of possible images. These can be points on curves or unions of many linear spaces. Theorem~\ref{th:first} follows in Section~\ref{sec:radical}.

\begin{thm}[Unmarked examples]\label{th:family}
For every $n\ge192$ and every finite field there is a family of concise $n$-cubes to which Theorem~\ref{th:first} applies with $w=11,b=3$. The source can be given after arbitrary changes of bases, and the target is unrestricted. Every contraction in every slot is singular over every extension field, and all pair adjoints are scalar over every extension. The ordered algebra for the recovered $W$ has radical of nilpotence index $\lfloor\sqrt{n/3}\rfloor+1$.
\end{thm}

Here concise means that no nonzero vector in any one slot gives the zero contraction. Pair adjoints are pairs of endomorphisms movable between two slots without changing the trilinear form. Section~\ref{sec:family} proves the theorem. The unmarked family is useful for distinguishing a hypothesis about a small slice space from one about a full tensor. These examples have no nonscalar pair adjoint on the full tensor, but the radical of the smaller system is substantial.

We give two further ways to obtain \eqref{eq:product} directly. Section~\ref{sec:pf} uses a Pfaffian on a parameter subspace or a quotient. Section~\ref{sec:perp} uses a semilinear form attached to hidden symmetric tensors in characteristic two. There the multiplicities of certain nilpotent lengths can grow without restriction. Each route has examples for which no individual slice is invertible.

\begin{lem}[Product correction]\label{le:scalar}
On three equal sides $n$ with $\gcd(n,q-1)=1$, a prescribed product test for unmarked trilinear forms suffices to test three prescribed determinants with that product.
\end{lem}
\begin{proof}
Let the three ratios of prescribed to actual determinants be $\alpha_i$.
Their product is one. Each has a unique $n$-th root $\beta_i$ in $k^\times$, and $\prod\beta_i=1$ by uniqueness. Multiplication of slot $i$ by $\beta_i$ preserves the comparison and effects the required correction.
\end{proof}

This observation applies to every prime side not dividing $q-1$. Theorems~\ref{th:first} and~\ref{th:family} do not require coprimality, since they read the determinants separately. Additional markings that forbid the indicated scalars would have to be treated separately in Lemma~\ref{le:scalar}.

\section[Prior work]{Prior work and the scope of the reductions}\label{sec:prior}

\subsection{The special-linear comparison question}

Chen, Grochow, Qiao, Tang and Zhang \cite[Open Question 1.9]{Chen} ask whether special-linear tensor isomorphism is contained in ordinary tensor isomorphism and whether the corresponding classes coincide. The direction from ordinary to special-linear comparison admits elementary padding. In each slot add one unused direction. Any original map extends by a scalar correcting its determinant. Conversely a comparison of padded trilinear forms carries the one-slot radicals to the corresponding radicals. It induces an isomorphism of the concise quotients. The original radical dimensions agree because the padded radical dimensions agree and one dimension was added to each. Choosing arbitrary identifications of these radicals lifts a quotient comparison to an ordinary original comparison.

The reverse direction is more delicate. For an ordinary transporter $\mathcal T$ let
\[
       \delta(f,g,h)=(\det f,\det g,\det h).
\]
If $\mathcal T$ is nonempty and $a$ is one of its elements, then
\[
       \delta(\mathcal T)=\delta(a)\,\delta(\Aut(A)).
\]
This is just composition of maps. It does not give a polynomial-time computation from an ordinary decision query. The decision bit alone supplies neither a movement nor generators for the automorphism group. Our reductions put the determinant requirements inside a larger instance. They apply to specified inputs to this reverse direction. We make no assertion about the unrestricted containment.

The simultaneous treatment of many tensors is motivated by the representation-theoretic reductions of Futorny, Grochow and Sergeichuk \cite{FGS}, the complexity results of Grochow and Qiao \cite{GQ,GQL}, and the formulation for classical groups in \cite{Chen}. In particular, the possibility of encoding systems of low-order tensors in ordinary tensor comparison is established prior work. We give a direct polynomial construction in Section~\ref{sec:packing} because we need to know that all the systems we build can be used over small fields and can retain a common map on a name that occurs many times.

\subsection{Distinguishing three algebraic tasks}

A tuple of matrices with ordered labels defines a representation of the quiver with two vertices and parallel arrows. Its endomorphism algebra is precisely \eqref{eq:rw}. Ordered comparison is a module problem. Module isomorphism and cyclicity can be treated deterministically in polynomial time over explicit finite fields \cite{CIK}. Computing a radical or decomposing an algebra is another task \cite{Ronyai,Iv,IQ}. Our use of the radical in Theorem~\ref{th:first} needs no decomposition into simple algebras. In characteristic two later in the paper we do use decomposition, and we state the corresponding characteristic-dependent algorithm explicitly.

A third task is to impose a specified character on a transporter when the label coordinates are free to move. Matrix semi-invariants and the invariant theory of quiver representations study related characters and polynomial functions \cite{DM,DMQ}. A nonzero semi-invariant of a prescribed weight on a given matrix space would be useful for evaluating a determinant ratio. Here the auxiliary functions are polynomials in the entries of \emph{maps} between objects. The comparisons act on these functions by substitution. This permits the use of a determinant even if all contractions of the input tensor are singular. It requires quantitative control of a quotient space of functions up through the determinant degree.

The method has a related antecedent in the use of matrix spaces for rank problems and the construction of subspaces with large deficiency \cite{IKS,IQS}. We use the noncommutative rank algorithm to recognize an intrinsic subspace in two families of examples. That algorithm is not a decision oracle for \eqref{eq:pencil}. In the examples its role ends once the intrinsic subspace has been found.

\subsection{Small parameter spaces and recent tensor algorithms}

The fixed-slice preprint \cite{Fixed} is especially close to the present problem. It considers a bounded number of slices and works with rank tests on homomorphism spaces to compute extension-field behavior for ordinary comparison. Here a bounded number of slices may be selected from a much larger space. The other slices stay in the original comparison problem. We project the linear solutions for a small part of the data onto one quotient at a time and retain spaces of polynomial functions of each projected map. A projection can be admissible for this purpose even though no isomorphism of full pencils has it as a component. The use of auxiliary families with this freedom is essential to Section~\ref{sec:layers}.

The recent determinant-one duality and field descent constructions in \cite{Dual} give another context for using duals and products in tensor systems. A duality between two special-linear problems is distinct from removing the determinant equations by an ordinary comparison. Work on signed counts and unique maxima \cite{Signed,Maximum} concerns the complexity of certifying or counting comparisons. Those conclusions alone do not give the reduction proved here. We do not use the certificate theorems in the proofs.

Algorithms for computing full transporters give a different route when time bounds in the field size and dimension permit them. The recent affine transport construction \cite{CL} deals in particular with invariant subquotients, using a cubic transporter algorithm in the setting of \cite{QZ}. The dependence on the field size in these algorithms is important. In this paper all our constructions of ordinary instances are polynomial in $\log q$. There is no bound here on the running time for deciding the resulting ordinary instances. The average-case questions for tensor isomorphism and related problems in \cite{Average} also have different quantifiers. Our results are worst-case implications under the stated structural assumptions.

\subsection{Polynomial arithmetic and classical forms}

The algebraic inputs for the function-space argument are the classical fixed-variable ideal membership bound \cite{Hermann,Asch}, elementary rank compression related to constructions in \cite{FG}, and determinant arithmetic over polynomial rings \cite{Berkowitz}. For Veronese varieties we give the needed quadratic-coordinate calculation directly, using the automorphism theorem for projective space in its standard line-bundle form \cite{Hartshorne}. We work with full polynomial relations, including at degrees where symmetric powers may exhibit modular phenomena.

Pfaffians already occur in algorithms for genus-two groups and pseudo-isometries \cite{BMW}. The relation between alternating three-forms and Pfaffian polynomials has a substantial history in topology \cite{CS,Suciu,Suciu3}. Our application keeps the sign of the determinant character, and uses an auxiliary parameter space on which the polynomial can be represented explicitly. The only use of the recent identity testing preprint \cite{Matoya} is identified in Section~\ref{sec:pf}. It is confined to a sufficient condition for selecting a point with a nonzero formal value.

Finally, centers and direct sums for forms have been studied from several viewpoints, including the use of center algebras in \cite{HLYZ}. Cheng's perpendicular filtration of $q$-bic forms \cite{Cheng} supplies the starting point for our characteristic-two calculation. We work with the partial diagonal of a symmetric form and have to track two maps on that filtration because the original tensor problem allows three independent changes. Our use of the filtration is to evaluate a determinant product including its possible cube-root factor.

These comparisons specify the scope of our claims. In particular the packing principle, the ideal membership theorem, the construction of shrunk subspaces, the existence of the Pfaffian polynomial and the perpendicular filtration are prior ingredients. We give full arguments for the way they enter the determinant tests.

\section[Encoding maps]{Encoding systems of maps in one three-tensor}\label{sec:packing}

We give the encoding needed later. This permits bookkeeping with based lines without passing to a search oracle. The problem of simultaneous comparison of distinguishable tensors is one of the standard forms of tensor isomorphism \cite{GQ,Chen,GQL}. We include a construction to specify exactly how the maps and constant data in this paper enter the ordinary decision.

\subsection{The allowed systems}

A system consists of finite-dimensional spaces indexed by distinct names, with bases for specifying its data. Opposite sides have the same dimensions at corresponding names. The data are a list of vectors, linear maps, bilinear maps and multilinear forms of bounded arity, using the named spaces and their duals. A comparison uses one isomorphism per name, the inverse transpose on its dual, and makes every indicated map commute. A named space has a basis to write matrices in. A \emph{fixed} basis must further be entered as a list of marked vectors. Zero-dimensional names and zero constraints forced by them can be removed.

The following conventions will often be used without introducing separate symbols for the new names.
\begin{enumerate}
\item For a subspace and a quotient use an injective and a surjective linear map respectively. Once the ambient movement respects the kernel and image, the actions on the two new spaces are forced. Kernels, intersections and inverse images are computed in the initial coordinates by elimination.
\item The canonical bilinear map to a tensor product forces the tensor product movement since decomposable tensors span. The evaluation pairing forces the inverse transpose. This also forces conjugation actions on endomorphism spaces. Quotients of tensor products can be specified by their quotient maps.
\item A fixed unit line has multiplication $1\cdot1=1$ in the given coordinates. Its comparison acts by a scalar $u$ satisfying $u^2=u$, hence $u=1$. Other lines come with coordinates but have variable multipliers. A nonzero product of basis elements with coefficient one on both sides forces multiplication of the two multipliers. Pairing to the unit line gives inversion.
\item To require multiplier $\lambda$ mark the source basis vector and $\lambda$ times the target basis vector. Chaining line products with repeated squaring realizes arbitrary binary powers in size linear in the exponent bit length. Each new line has its own name, even when two multipliers are constrained to coincide.
\end{enumerate}
All these assertions include the converse extension assertion. For example, if two line multipliers are given, there is exactly one on the product line making the nonzero multiplication commute. In particular the procedure does not require choosing a primitive element of $k^\times$.

\begin{prop}[Packing]\label{pr:pack}
A list of the above constraints reduces by a deterministic polynomial-time many-one reduction to ordinary three-tensor comparison over the same field. Each comparison of systems extends to a comparison of the output tensors. Each comparison of the outputs gives a comparison of systems. The proposition works over arbitrary fields.
\end{prop}
\begin{proof}
First make every constraint a trilinear form. Use dual evaluation for an output space, intermediate tensor products for larger arities, and fixed unit factors for smaller arities. To avoid any circularity, keep the multiplication on the unit line itself as a bilinear map with one output, represented by evaluation on its dual. It is already trilinear. Split repeated occurrences of each name into fresh copies, one per occurrence. We will recover the relation among the copies below. These reductions cost polynomial size, since the arities of the original constraints are bounded and all newly inserted maps have bounded arity.

\paragraph{Three argument lists.}
Place each triple of copies in three different argument lists. A copy will be called a center. Its sign is positive for a primal argument and negative for a dual argument. Let $T$ be the sum of the trilinear constraints in their fresh arguments. By setting all other centers to zero, each constraint can be recovered separately from $T$ if the centers are preserved. Add unused centers to ensure that each name occurs in both signs in every list. Pair each positive center with every negative center of the same name lying in another list, using the coordinate evaluation. With one copy of each sign in every list this gives a cycle on six vertices. Every additional center is connected to this cycle. Consequently preserving all pairings on the separate centers imposes exactly the desired named maps and duals.

For each center add two new copies of its dual in the next argument list, taken cyclically. Call them its leaves. Add a pairing of that center with each of its leaves. Assign every pairing its own label $e$, placed in the third argument list, and write $B_e$ for the pairing. Pad with labels having zero $B_e$ to give the same number $t\ge2$ of labels in each list. These labels will be independent scalar arguments $z_e$. Set $d$ equal to the total dimension of the centers and leaves across all three lists. Put
\[
 L=10(d+3t+1),\qquad H=100tL.
\]
For a label $e$ at position $j$ in its list, take two further spaces of dimension $h_e=H+jL$, one in each other list. Give this pair its own dot product $P_e$. None of these spaces is used in any other pairing. Use the trilinear form
\begin{equation}\label{eq:packed}
 T+\sum_e z_e(B_e+P_e)
      +\prod_{i=1}^3\left(\sum_{e\text{ in list }i}z_e\right).
\end{equation}
The dimensions are polynomial in the size of the initial system. The output need not have equal sides.

\paragraph{Recognizing the scalar arguments.}
Let $E_i$ in list $i$ be the subspace on which all its $z_e$ vanish. A contraction along a member of $E_i$ has rank at most $d+2t$. Indeed the center part costs at most $d$ and every other entry touches a scalar row or column. A member outside $E_i$ gives rank at least $H$ on the additional dot products alone. Thus the three subspaces are preserved.

For a class modulo $E_i$, restrict the other two arguments to their $E$-spaces. The rank of the resulting contraction for \emph{any} lift lies between
\[
 \sum_{e:z_e\ne0}h_e
 \quad\text{and}\quad
 d+\sum_{e:z_e\ne0}h_e .
\]
This holds because the additional dot products are on disjoint summands without cross terms. Within one list the intervals for singleton supports are disjoint and end before $2H$. The zero class contributes at most $d$. The induced maps therefore preserve every scalar coordinate line of each quotient. Write the comparison on the direct sum of the three lists as
\[
  (z,u)\longmapsto(\Delta z,Au+Jz),
   \qquad \Delta=\operatorname{diag}(\delta_e),\quad
   u\in E=\bigoplus_i E_i .
\]
All maps here respect the list indices. We analyze the possible shifts $J$ since they could otherwise change the equations on the centers.

\paragraph{Finding the center projections.}
Setting $z=0$ gives $T'(Au)=T(u)$, with each term evaluated in its three slots. Let $E_0$ be the direct sum of the three radicals of $T$ on the three $E_i$, namely the directions annihilating all contractions against the other two slots. This contains the leaves and the additional dot-product directions and can contain some centers. Let $Q_e$ be the symmetric bilinear form on $E$ obtained from $B_e+P_e$ by placing the pairing and its transpose in the two off-diagonal blocks, zero elsewhere. Comparing the terms with one scalar argument and two arguments in $E$, one of the latter in $E_0$, gives
\begin{equation}\label{eq:onez}
 \delta_e Q'_e(Au,Av)=Q_e(u,v)\qquad(u\in E_0,\ v\in E).
\end{equation}
The potential contribution with $Jz$ in a slot of $T'$ vanishes by the radical condition. These comparisons are of tensor entries, or equivalently of formal coefficients in disjoint sets of variables. No division by two or three is involved.

For a label $e$ of a leaf of center $p$ set
\[
 L_e=E_0\cap\bigcap_{f\ne e}\rad Q_f,\qquad
 I_e=Q_e(L_e,-)\subseteq E^*.
\]
By \eqref{eq:onez} these subspaces are carried to their counterparts with the appropriate primal and dual actions. Each center still has another leaf pairing, so its component in $L_e$ vanishes by testing against that leaf. Every other leaf component vanishes by the pairing with its center, and all additional dot-product directions outside the pair for $e$ vanish. Conversely the leaf for $e$ and the additional pair for $e$ lie in $L_e$. Thus $I_e$ is the sum of the entire coordinate dual of center $p$ and the coordinate duals of the additional pair for $e$. For two distinct leaves of $p$ the intersection is exactly the coordinate dual of $p$. This proves that $A$ induces a separate isomorphism on every center projection.

Let $E_*$ be the common kernel of the center projections. It consists of the leaves and the additional directions. On $E_*$ the common radical of all the restricted $Q_e$ is precisely the leaf space. Hence that space too is intrinsic. Within it one isolates each leaf by taking all the kernels except its own in \eqref{eq:onez}, testing against arbitrary $v\in E$.

\paragraph{Removing the shifts.}
Consider the identity of forms under the displayed substitution and take the terms quadratic in scalar coordinates and linear in a single other direction. Choose the other direction so that its target $Au$ lies in a specified leaf of center $p$, with label $e$. The corresponding source direction is a leaf, so there is no such term on the source. On the target the only contribution is $\delta_e z_e$ times the evaluation of the leaf on $(Jz)_p$. Since all such evaluations vanish identically, $(Jz)_p=0$. The same test against each additional dot-product space now kills its partner component in $Jz$. For this latter test the preimage is in $E_*$ and the source has no terms with two scalar arguments and a direction in $E_*$. Thus the shift lands in the leaf space.

On setting $u=0$, the only remaining terms are the product of the three sums in \eqref{eq:packed}. Equality forces $\delta_e\delta_f\delta_g=1$ whenever $e,f,g$ are in three different lists. Hence the $\delta_e$ are constant within each list and these three constants multiply to one. Divide each entire target list map by its constant. This preserves the trilinear identity and makes $\Delta$ the identity.

Finally the comparison of one scalar and two $E$ arguments now gives \eqref{eq:onez} for \emph{all} $u,v\in E$ because $Jz$ has no center component. For labels between centers there is one remaining point to check. The images of $E_*$ project onto all additional directions modulo the leaves. For a pairing label between two centers, the form $B'_e$ vanishes against $E_*$, so $Q_e$ against $E_*$ forces the additional components of the image of any center at that label to vanish. This last assertion only needs to be used for labels between centers. It follows that all evaluations between centers are preserved. The connected pairing graphs identify their maps with named maps and inverse transposes. The $z=0$ equation then gives exactly all required constraints.

Conversely take those maps on the corresponding centers and their inverse transposes on leaves. Use identity on the scalar and additional arguments with no shifts. This extends every system comparison and proves the proposition.
\end{proof}

\section[Short presentations]{Determinants from short presentations}\label{sec:pres}
Work over an explicit finite field $k$ of arbitrary characteristic. Write a tensor as $A:V\to\operatorname{Hom}(X,Y)$ with comparisons
\[
 hA(v)=B(fv)g .
\]
In these coordinates the three-slot determinant product for the trilinear form is $\det f\det g/\det h$.

\begin{thm}\label{th:bounded}
Fix two constants $w,b$. Suppose a single subspace $W\subseteq V$ of dimension at most $w$ must be carried to its counterpart on the target. Assume the algebra
\[
 R_W(A)=\{(u,v)\in\operatorname{End}(X)\times\operatorname{End}(Y):
                 vA_i=A_i u\text{ for all slices on }W\}
\]
has dimension at most $b$. Then one can force the determinants of $g,h$ as multipliers of based lines in an ordinary comparison of named spaces and maps. When $A$ is injective one can force the determinant of $f$ as well. All the original comparisons extend. The construction takes deterministic polynomial time in the dense input length including the bit length of the field.

Consequently arbitrary simultaneous monomial equations on the three determinants, with binary exponents, reduce to \textbf{one ordinary three-tensor comparison over the same field}. This consequence holds even for noninjective $A$. No restriction is imposed in advance on the invertible transformation of $W$. No flag, invertible slice, rank condition on a blow-up, or factorization oracle is needed. The other dimensions, including $\dim V$, may grow independently.
\end{thm}
If $W$ is intrinsically recoverable, this is a theorem on unmarked tensors. A recovery procedure for a family of examples with all contractions singular is given below. In particular the determinant product on prime-sided cubes is covered under the stated subspace condition. The condition is substantive. The proof does not establish the unrestricted reduction in \cite[Question 1.9]{Chen}.

\begin{thm}\label{th:central}
For one mode $X$ it suffices instead to have a matched subspace $D\subseteq\operatorname{End}(X)$ of dimension at most $w$ whose common centralizer has dimension at most $b$. Every comparison must carry $D$ by conjugation onto the corresponding target subspace. Then one can force the determinant on $X$ with no condition on its other incident maps. In particular a bounded-dimensional intrinsic subspace generating the full matrix algebra suffices. One may apply this test independently to several modes.
\end{thm}
\subsection{Functions transported by substitution}\label{sec:short}

Consider any underlying comparison problem on named spaces with polynomial-size linear and multilinear constraints. Fix an object $A$. For $C=A,B$, use the set of comparisons from $A$ to $C$, including comparisons over every commutative $k$-algebra. Retain the matrix $x$ of the comparison on one chosen mode of dimension $n$. Let $F_d(C)$ be the space of homogeneous degree-$d$ polynomials in the entries of $x$, modulo the polynomials vanishing on these comparisons over \textbf{all} such algebras. The use of all algebras allows ordinary ideal membership, even for nonreduced equations.

Assume for now that $F_1,\ldots,F_n$ can be computed with their multiplication maps by degree one, their maps from the initial linear coordinate spaces and the class of $\det x$. The following construction forces the determinant on that mode. Include $F_d(A)$ on the source and $F_d(B)$ on the target. All these spaces use the same fixed source $A$ in their definition. A comparison with matrix $g$ induces
\[
 F_d(A)\longrightarrow F_d(B),\qquad P(x)\longmapsto P(g^{-1}x).
\]
Indeed left composition and its inverse give mutual bijections of the two comparison sets over every commutative $k$-algebra. Force this map in degree one by marking the quotient from the linear forms on $\operatorname{Hom}(X_A,X_C)$. The domain $X_A$ here is an extra based space fixed by its marked basis, while $X_C$ carries the actual comparison. Use evaluation and tensor product maps to impose the indicated dual action. Then mark the multiplication maps $F_{d-1}\times F_1\to F_d$. Products span, so these determine every higher map.

The determinant class on the source is nonzero by the identity comparison. Its image must be the target determinant class times $(\det g)^{-1}$. Mark the inclusion of a based line taking its basis element to the determinant class on each side. This forces the reciprocal multiplier. A bilinear product into a fixed unit line gives the desired multiplier. If a dimension or nonvanishing check fails one can return an impossible system. No comparison was lost by these checks.

We next give a deterministic way to realize these spaces without listing the degree-$d$ monomials in $n^2$ entries.

\subsection{Computing the function spaces from short presentations}

A presentation consists of polynomial equations in a bounded number of variables and a matrix of polynomials in those variables producing $x$. The number of equations, their degrees and the degrees of the matrix entries may be polynomial in the input length. We allow polynomially many presentations, with the following two properties.

\begin{enumerate}
\item Each solution over any commutative $k$-algebra gives the indicated matrix of a comparison.
\item Every comparison over a commutative $k$-algebra $S$ occurs locally among the presentations. More precisely one may first pass to a finite field extension of the coefficients by tensoring with $S$, then localize at each maximal ideal. In each localization at least one presentation must represent the given matrix.
\end{enumerate}
For a presentation with coordinates $t$ and equations generating $I\subseteq k[t]$, substitute its matrix into a coordinate polynomial and take its residue class modulo $I$. Take the list of these classes over all presentations. The kernel is exactly the relations in the substitution construction. Necessity follows by using the universal point in $k[t]/I$. For sufficiency, a zero list gives vanishing at every represented point. Vanishing in all indicated localizations implies vanishing before localization, by taking a maximal ideal containing the annihilator of any nonzero element. Extension of the coefficient field was injective on the original vector space.

The use of all commutative algebras here can be formulated without any choice of rational points. Suppose a family is given by finitely many charts and every chart includes an inverse for each designated unit, with equations $u b=1$. In the universal quotient ring of a chart, the coordinate classes themselves satisfy the equations. Vanishing on the chart over every algebra therefore implies vanishing modulo the equations, including their nilpotent structure. Conversely a true congruence in that ring remains valid on substitution into every algebra. The same is true for a linear combination with given coefficients in $k$. The maps needed in the ordinary tensor comparison, however, are only the actual $k$-linear changes of coordinates. This distinction lets us use universal identities in a proof of a decision statement over a finite field.

All polynomial spaces used through degree $n$ after substitution have polynomial dimension, by the fixed number of parameters per presentation. To compare polynomials modulo $I$ use the Hermann bound \cite[Introduction]{Asch}. For boundedly many variables, polynomial bounds on the degrees of the generators and tested polynomial give a polynomial bound on the degrees of sufficient coefficients in an ideal expression. Thus linear algebra with monomial multiples suffices. One can test every linear dependence of a list of residue classes simultaneously by including the unknown coefficients of the dependence.

Begin with the substituted coordinate functions in the direct sum of the rings. At each degree keep a basis of the span, with its polynomial representatives. Multiplying the preceding basis by the degree-one basis and finding dependencies gives the new basis and multiplication map. Representatives can always be chosen as a sublist of the products, so the degree bound grows only linearly with the step. The determinant is calculated directly on each polynomial matrix by polynomial arithmetic, then expressed in the resulting basis. For example fraction-free elimination uses minors of polynomially bounded degree. This proves the required complexity bound, with no test of rational solubility of a presentation.

\subsection{A parameter matrix and a bounded kernel}

Let $U$ have a bounded number of unknown entries, and let $L(U)$ be a polynomial matrix with $N$ columns and $H$ rows. We seek a column $z\in\ker L(U)$ and may impose additional polynomial equations on $U,z$ and unit conditions using inverse variables. We need only a bounded number of inverse variables. Suppose at every desired solution over any commutative algebra the kernel is a direct summand of rank $b_0\le b$, and $L(U)$ is locally equivalent by invertible row and column operations to the fixed rank-$r$ matrix with $r=N-b_0$ diagonal ones and other entries zero.

Use two extra variables $s,t$ and matrices
\[
 P_{ij}=s^{ij}\ (1\le i\le r,\ 1\le j\le H),
 \qquad Q_{ij}=t^{ij}\ (1\le i\le N,\ 1\le j\le r).
\]
Put $M=P L Q$, $\Delta=\det M$, and
\[
 D=\Delta I_N-Q\operatorname{adj}(M)P L .
\]
For $r=0$ take $\Delta=1$ and $D=I_N$. For every set $J$ of $b_0$ column indices use a presentation
\[
 z=\sum_{j\in J} c_j D e_j .
\]
Impose $\Delta$ invertible, $Lz=0$, and all the other required equations after substitution. This takes boundedly many variables and polynomially many presentations. The determinants and entries involved have polynomial degree.

To prove coverage, first work over a field at a matrix $L$ of rank $r$. Write $L=AB$ with $A$ of full column rank $r$ and $B$ of full row rank $r$. Then $\det(PA)$ is a nonzero polynomial in $s$. Indeed by constant column operations place a basis of the column space in echelon form with distinct last nonzero row numbers $j_1<\cdots<j_r$. The leading term of the determinant comes uniquely from using those last entries paired in increasing order with the exponents $1,\ldots,r$, by strict rearrangement. The transposed argument gives the same conclusion for $\det(BQ)$ in $t$.

If necessary extend the base field so its size exceeds both individual degrees. If the original field is too small then an extension of polynomial cardinality suffices, found by listing monic polynomials of the required degree and testing irreducibility by Frobenius powers and gcds. Over each residue field after this extension, some $s,t$ from the extended base make $\Delta$ nonzero. In the corresponding local ring $\Delta$ is a unit. Because $L$ has the stated split rank and $PLQ$ is invertible, $P$ restricts to an isomorphism from $\operatorname{im}L$ to the free rank-$r$ module. Indeed it has a right inverse and both modules are free of rank $r$ locally. Consequently $D/\Delta$ is a projection onto $\ker L$. Some $b_0$ columns of $D$ form a basis there, by first choosing independent columns modulo the maximal ideal and then lifting the invertible basis matrix. These columns express the desired $z$. This verifies both presentation properties.

\subsection{Application to tensor comparisons}

Write $A_i$ for slices in an adapted basis starting with a basis of $W$. Use corresponding notation $B_i$ on the right. First suppose $A$ is injective, and use the same test on $B$. Let $U$ denote the matrix of the restriction to $W$. The unknown $z$ is the list of entries of $g,h$. Take the linear system
\[
 h A_i=\left(\sum_{j\le\dim W} U_{ji} B_j\right)g
 \qquad (i\le\dim W).
\]
At any solution with invertible $g,h$ this linear system on new unknowns $(G,H)$ is, by writing $(G,H)=(g u,h v)$ and multiplying the equations on the left by $h^{-1}$, precisely the constant system defining $R_W(A)$. This holds over arbitrary commutative algebras. Constant row reduction over $k$ gives exactly the split-rank assertion of the two-parameter compression.

Impose invertibility of $g,h,U$ by inverting the product of their determinants. For all remaining slices compute the only possible $f$ by applying a fixed left inverse to the target slice inclusion to each $hA_i g^{-1}$. This is polynomial in the parameters using the inverse variable and the adjugate. Check the full tensor equations, agreement on $W$ and invertibility of $f$. These are polynomially many polynomial equations of polynomial degree in the bounded set of parameters. In the preceding constructions take the underlying problem to be this marked tensor comparison. We now have the required presentations separately for self-comparisons and for comparisons to the target. Thus the three determinants can be forced simultaneously.

If the label inclusion has a kernel $K$, quotient by it, replacing $W$ by its image. Compare kernel dimensions and the dimensions of $W\cap K$ first. The ordered algebra is unchanged because the restricted slice span is unchanged. Every comparison after quotienting lifts by choosing bases of the kernels adapted to these intersections and sections carrying the marked quotient spaces into the original marked spaces. In particular the two matrix maps are unchanged. When $K\ne0$ the determinant on $K$ can be chosen arbitrarily, so a free additional line multiplier suffices to account for the full label determinant.

For Theorem~\ref{th:central} use the underlying problem of conjugating the named subspace $D$ to $D'$. Write the equations
\[
 gM_i=\left(\sum_j U_{ji} M'_j\right)g
\]
in the two chosen bases of the subspaces, with $g,U$ invertible. At an actual comparison the kernel of the linear equations for fixed $U$ is left translation by $g$ of the common centralizer. The same proof applies. In a larger problem one simply imposes this auxiliary comparison on the same $g$.

Finally products of line multipliers and binary powers are forced by bilinear multiplication, with inversion by a product fixed to one. Constants are imposed by marked vectors. Use Proposition~\ref{pr:pack} for a single ordinary three-tensor decision. This proves both theorems.

\section[Intrinsic slices]{A family with no supplied subspace}\label{sec:smallfamily}

The subspace in Theorem~\ref{th:bounded} can occur even on concise odd cubes with \textbf{scalar pair adjoints and all contractions singular}. We give examples in every odd side $n=2r+1$, $r\ge14$, over every finite field, including prime sides coprime to $|k|-1$. The source may be given in completely arbitrary bases and the target may be arbitrary.

Let
\[
 X=X_0\oplus X_1,\qquad Y=Y_0\oplus Y_1,\]
\[
 \dim X_0=\dim Y_1=r+1,\quad \dim X_1=\dim Y_0=r.
\]
Let $A_0,A_1:X_0\to Y_0$ respectively delete the last and first coordinates, and $B_0,B_1:X_1\to Y_1$ be the corresponding transposes. Take $A_2,B_2$ to have just a one at $(1,1)$ in the respective rectangular formats. View each as a block map zero elsewhere. Set
\[
 W=\langle A_0,A_1,B_0,B_1,A_2+B_2\rangle.
\]
Let $I$ be the set of even indices strictly between $1$ and $r$. Choose \textbf{any} $(n-5)$-dimensional matrix space $S:X_1\to Y_0$ supported on $I\times I$, again as a block. This is possible since $|I|^2\ge 2r-4$. Use $V=W\oplus S$ with the inclusion into $\operatorname{Hom}(X,Y)$ as the tensor.

Every matrix is singular since it sends $X_0$ into $Y_0$. A contraction in either other mode has rank at most $5+|I|<n$, by separating $W$ from $S$. The inclusions and deletions have no common input kernel on their respective blocks and their images jointly span those output blocks. The pencil is injective, so the tensor is concise.

\subsubsection{Recovering the subspace}

Call a space $U\subseteq X$ shrunk if the joint image $V U$ has dimension less than $\dim U$. Over every extension the unique shrunk space is $X_0$. To see this, for the projection $U_1$ onto $X_1$, the two shifted inclusions of $U_1$ have joint dimension strictly greater than $\dim U_1$ if $U_1\ne0$. Otherwise the two copies would coincide, impossible by the first occupied row. For $U_0=U\cap X_0$ the two deletions give joint dimension at least $\dim U_0-1$, with a strict loss only for $U_0=X_0$. Indeed a loss forces both end vectors into $U_0$ and equality of the images. Starting with the first end vector and matching its first deletion by a second deletion then forces the next basis vector, and induction gives all of them. These two image bounds add since the corresponding arrows use different output blocks. This proves uniqueness.

Recover $X_0$ by the constructive noncommutative rank algorithm of \cite[Theorem 1.5 and its proof]{IQS}. Work if necessary in an extension meeting the polynomial field-size bound, constructed as in the two-parameter compression. Uniqueness guarantees descent by taking reduced row echelon coordinates. Recover $S$ as the space of slices vanishing on $X_0$ \textbf{and} with image in $Y_0=VX_0$. These conditions leave precisely $S$, by independence of the three rectangular matrices on each diagonal.

Use all triples of endomorphisms $p,q,D$ satisfying
\[
 qM-Mp=D(M)\quad(M\in V),\qquad D\in\operatorname{End}(V).
\]
This space is intrinsic by transport and computed by linear equations. For every such triple $p,q$ are block diagonal. In fact the lower-left blocks vanish by using $A_0$ and $B_0$ separately. The upper-right blocks satisfy
\[
 A_0p_{01},A_1p_{01},q_{01}B_0,q_{01}B_1\in S.
\]
The two deletions force $p_{01}=0$ since $I$ omits both endpoints and has no consecutive pair. The two restrictions to columns likewise force $q_{01}=0$.

Thus every $D$ preserves $W$ and $S$. The projection onto $S$ along $W$ occurs among these $D$, by using the projections $p,q$ onto the two index-zero blocks. Consequently $W$ is the unique complement to $S$ invariant under every $D$. To compute it solve for a projection onto $S$ restricting to the identity there and commuting with every $D$. These are linear equations, and the kernel of the solution is the desired complement.

A target failing any required step may be rejected, since every isomorphic target has the same intrinsic data. In particular no uniqueness decision for shrunk spaces of an arbitrary target is needed. This is a source-family promise.

\subsubsection{Ordered algebra and pair adjoints}

For ordered endomorphisms fixing the labels in the sense $qM=Mp$ on $W$, comparison of the two deletions and the two inclusions gives independent scalars on the two diagonal pairs. For example $A_0p_{00}=q_{00}A_0$ says that the first $r$ rows of $p_{00}$ equal $[q_{00}\ 0]$, and $A_1p_{00}=q_{00}A_1$ says its last $r$ rows equal $[0\ q_{00}]$. Overlap forces constant diagonals and vanishing off the diagonal. Transpose for the other pair. Off-diagonal blocks vanish as above. All these choices work, so $\dim R_W=2$. For the whole pencil a nonzero member of $S$ forces equality of the two scalars.

For the other two pair adjoints one must check the right and left idealizers of the entire slice space. Indeed an operator movable from the label mode to an input or output role gives exactly a right or left multiplication preserving the span, using transposition on the dual role. Conversely injectivity determines the label operator from such multiplication.

If $Vp\subseteq V$ then the previous block argument with $q=0$ makes $p$ block diagonal. Each $A_i p_{00}$ for $i=0,1$ belongs to the span of $A_0,A_1$ because the other diagonal block is zero. Comparing the overlapping rows of $p_{00}$ forces $p_{00}$ scalar. Explicitly the first $r$ rows have entries $(a,b)$ at positions $(j,j+1)$ of row $j$, and the last $r$ rows have entries $(c,d)$ at the same positions in their own row numbering. Equality on the overlap gives $b=c=0$ and $a=d$. Also $B_0 p_{11}$ belongs to the span of the two inclusions, so its zero last row makes $p_{11}$ scalar. Applying the condition to $A_2+B_2$ equates these scalars. Transposition and interchange of the two diagonal blocks prove the left idealizer assertion in the same way. This proves the scalar pair adjoint claim.

The restricted system for this family therefore uses $w=5$ and $b=2$. The moving five-dimensional subspace is recovered from a singular pencil, and the comparison is allowed to move it without matching any chosen basis of its slices.

\section[Veronese coordinates]{Growing subspaces and Veronese coordinates}\label{sec:ver}

The bound on $\dim W$ in Theorem~\ref{th:bounded} can be removed under either of the following alternatives, retaining the bound on $\dim R_W(A)$. For clarity take the injective case.

\begin{enumerate}
\item The comparison on $W$ must carry by conjugation a bounded-dimensional subspace of $\operatorname{End}(W)$ with bounded-dimensional common centralizer.
\item In given coordinates on each $W$, the comparison preserves the degree-two relations of the degree-$d$ Veronese embedding on $a$ variables, with $a\ge2$ bounded and $d\ge1$ arbitrary. Here $\dim W=\binom{d+a-1}{a-1}$. Use coordinates indexed by degree-$d$ monomials, so the points of the cone are represented by the lists $(x^\nu)_{|\nu|=d}$. We require preservation of the \textbf{space of formal quadrics} vanishing on that parametrization. It is computed by multiplying monomials.
\end{enumerate}
In the first case, the proof of Theorem~\ref{th:central} already supplies polynomially many presentations with boundedly many variables for the matrix $U$ on $W$. Substitute them into the equations for $g,h$ and repeat the construction of the two-parameter compression. Products of the two polynomial list lengths remain polynomial, and the numbers of variables add. The local coverage argument applies twice. If needed choose the auxiliary field large enough at once for both steps and make both choices in the same local ring.

For the second case every allowed $k$-matrix is a scalar times the action induced on the Veronese coordinates by an invertible $a$-by-$a$ matrix. Here are details addressing the characteristic. The quadrics include
\[
 z_\mu z_\nu-z_{\mu'}z_{\nu'}\qquad(\mu+\nu=\mu'+\nu').
\]
Any two products of equally many coordinates with equal total multi-index agree modulo these quadrics. Indeed write the factors as rows of $d$ letters and reorder the joint multiset by exchanges between two rows at a time. Thus $z_\nu^d=\prod_i z_{d e_i}^{\nu_i}$ on the zero set. At a nonzero point some $z_{d e_j}$ is nonzero. Normalize it to one. The same exchange rule with $d-1$ extra copies of $z_{d e_j}$ gives $z_\nu=\prod_i z_{(d-1)e_j+e_i}^{\nu_i}$. This proves the projective zero set is precisely the embedded projective space, with regular inverse on the displayed charts.

The induced projective automorphism is linear over $k$. Indeed the Picard group of projective space is generated by the hyperplane class, whose positive generator is preserved by an automorphism, and the global sections of that class are the linear forms. Remove the induced map in monomial coordinates. The remaining projective transformation fixes the Veronese variety pointwise over the algebraic closure. That irreducible variety spans the space by linear independence of the distinct monomials. Since the eigenvectors of a matrix lie in the finite union of its eigenspaces, one eigenspace must contain this variety, so the matrix is scalar.

Accordingly introduce the small invertible map and a free scalar as additional comparisons. The action on monomial coordinates is the dual of the corresponding action on homogeneous polynomials, with inverse changes of variables as required by the dual convention. It is forced by the successive symmetric multiplication maps on the dual variables and ordinary duality. Their dimensions are polynomial since $a$ is fixed. Its entries before or after inversion are polynomial in boundedly many matrix entries and a determinant inverse, of polynomial degree. Use this presentation for $U$ in the two-parameter compression. Here the substitution and presentation arguments are applied to the \textbf{enlarged} system over all commutative algebras. The preceding projective argument only needs to guarantee that every original comparison over $k$ lifts. This avoids any smoothness assumption on a stabilizer scheme.

For example the second case allows three variables and degree $p-1$ in characteristic $p$ with $p$ growing. The monomial convention and multiplication maps work also at degrees at least $p$, without identifying ordinary symmetric powers with divided powers. Both alternatives require the stated structures to be matched or intrinsically available. They do not recover a Veronese presentation from an arbitrary tensor.

\subsection{What the presentation calculation costs}

We record quantitative details because there are two different kinds of boundedness in the proof. Let $t_0$ bound the number of indeterminates in a chart, $D_0$ bound the degrees of the chart equations and the retained entries, and $n$ bound the size of the retained matrix. We may increase $D_0$ to be at least one. Set
\[
 d=nD_0,\qquad H=(2d)^{2^{t_0}} .
\]
To find dependencies at any stage it suffices to solve equations in coefficient arrays on at most
\[
              \binom{t_0+H+d}{t_0}
\]
monomials for that chart. Indeed, test the relation with unknown scalar coefficients against unknown polynomial multiples of the chart equations. Hermann's bound applies separately after choosing the coefficients of any true relation \cite{Hermann,Asch}. The degree bound $H$ for the multipliers is independent of that choice. Thus projecting the solution space onto the scalar coefficients finds the full kernel. Using a direct sum of the arrays imposes every chart test on the same coefficients. For fixed $t_0$ the binomial bound is polynomial in $d$. The coefficients may live in a polynomial-degree extension if one restricts back to $k$ in the final array.

The number of coordinate monomials before substitution is irrelevant to this count. At degree $e$ keep just a basis of products, represented on the charts by arrays of degree at most $eD_0$. Their number is bounded by the sum of the chart array sizes for that degree. To reach the next degree use products of the retained basis with the degree-one generators. The input to each further linear system has polynomial size. A determinant tested against that span can be made by division-free characteristic-polynomial computation \cite{Berkowitz}. Alternatively, for polynomial matrices in fixed variable dimension use interpolation with more than the degree bound in each coordinate. One must interpolate the formal determinant before passing to a chart quotient. At that point agreement at the interpolation points has its usual polynomial meaning. These points need not satisfy any comparison equation.

For the two compression variables the degrees admit a direct estimate. If the unknown linear array has $M$ rows and $N_0$ columns and the desired rank is $r$, each compressed entry has additional degree at most $r(M+N_0)$ in the two variables together. An $r$-row determinant multiplies this bound by at most $r$. The adjugate and products in the projection add at most a further polynomial factor. The only list that might require choosing $r$ columns of a very large matrix has been replaced by two indeterminates. The choices still made explicitly have bounded cardinality per choice, such as $b_0$ column indices. This is the role of the leading-term argument, related to rank condensation \cite{FG}.

\begin{ex}[Nilpotent equations]
An equation $z^2=0$ over a field has only the point zero in every field extension. But the function $z$ has nonzero class in $k[z]/(z^2)$. If a chart retains
\[
                   \begin{pmatrix}1&z\\0&1\end{pmatrix},
\]
one obtains a contribution from the upper-right entry even after extending the coefficient field. Evaluation only at field points would not implement the stated calculation. Working in the quotient gives one linear space on which changes of coordinates act even when no smoothness statement is available. For the determinant test the extra class is harmless. The determinant of the retained matrix is one throughout, so its multiplier is forced to be one.
\end{ex}

\begin{ex}[A moving pencil in dimension two]
Take $X=Y=k^2$ and the two-dimensional label space with slices $I$ and $N=E_{12}$. Its ordered algebra consists of pairs $(u,u)$ with $u=aI+bN$. A change on the labels acting by $I\mapsto cI$ and $N\mapsto dN$, with $c,d\ne0$, is realized by $g=\operatorname{diag}(d/c,1)$ and $h=cg$. The product \eqref{eq:product} equals $d/c$. Replacing $g,h$ simultaneously by $g u,h u$ changes both matrix determinants by $a^2$ if $a\ne0$. The label determinant stays $cd$. This calculation distinguishes an individual determinant from the determinant ratio and illustrates why preserving only the isomorphism relation on the two-dimensional span is insufficient for the joint problem.
\end{ex}

\begin{rem}[The field size]
If an auxiliary field of size larger than $D$ is required, and $|k|\le D$, choose the smallest degree $a$ with $|k|^a>D$. Then $|k|^a\le D^2$. Enumerating monic degree-$a$ polynomials and even enumerating trial divisors of degree at most $a/2$ costs polynomial time in $D$ and the field description. Existence of irreducibles in every degree and explicit field arithmetic are standard \cite{LN}. If $|k|>D$ one can take the first $D+1$ field elements in an explicit coordinate ordering without iterating over all of $k$.
\end{rem}

\section[Recovering the layers]{Recovering the three determinants one quotient at a time}\label{sec:layers}
Let $k$ be any explicitly presented finite field. Work with $A:V\to\operatorname{Hom}(X,Y)$, using $hA(v)=B(fv)g$. Suppose first that $A$ is injective. Take increasing flags from zero to the whole spaces on $X$ and $Y$, with nonzero successive quotients $X_i,Y_j$. Each flag and each subspace mentioned as matched below must be carried to its target counterpart. They may be marked as extra data or intrinsically recovered in polynomial time.

\begin{thm}\label{th:layers}
Fix constants $w,b$. For each $X_i$ and each $Y_j$ choose a matched subspace $W\subset V$ of dimension at most $w$. The choice may differ for every quotient. Form the algebra
\[
 R(W)=R_W\cap\big(\End_{\rm fl}(X)\times\End_{\rm fl}(Y)\big),
\]
where $\End_{\rm fl}$ denotes endomorphisms preserving the respective flags. For the given quotient require that \textbf{the image} of its chosen $R(W)$ on just that quotient have dimension at most $b$. Then simultaneous prescriptions on all three determinants reduce deterministically in bit-polynomial time to one ordinary three-tensor comparison over $k$. More generally any list of monomial equations in the determinants with binary exponents can be imposed.
\end{thm}
There is no bound on the dimensions of the quotients, the length of the flags, the dimensions of the algebras $R(W)$, or even the dimension of their joint diagonal images across all layers. In particular these hypotheses suffice to remove the determinant-product equation on a prime-sided cube. The proof extends Theorem~\ref{th:bounded} in two ways. Only small images of spaces of linear solutions are required. Different layers can use independent, potentially incompatible linear solutions in the auxiliary calculation.

\subsection{Polynomial functions on larger families}

Use the construction of Section~\ref{sec:short}. We spell out a useful freedom in its input. For a mode or subquotient $D$ with actual movement $a$, take auxiliary families of matrices from the fixed source $D_0$ to $D_C$, for $C$ equal to the source or the target. They are defined on all commutative $k$-algebras. It suffices that the source family contain the identity, and that \textbf{each actual comparison over $k$} give bijections of these families by $x\mapsto ax$ over every such algebra. Members of the families need not come from comparisons.

Indeed use the spaces of homogeneous polynomials of degrees $1,\ldots,\dim D$ in the entries of $x$, modulo vanishing on the respective families over all algebras. For any actual comparison substitution $P(x)\mapsto P(a^{-1}x)$ respects the relations in both directions. Include the degree-one quotient arrow with the source coordinate index held fixed, and successive multiplication maps. These arrows force precisely that action because products span. The identity ensures nonvanishing of the determinant class on the source. The determinant class goes to $(\det a)^{-1}$ times its counterpart. Mark its line and invert the multiplier by duality. A dimension mismatch or a zero target determinant class rules out comparison. These operations only constrain actual comparisons through their forced multipliers.

For computation it suffices to have polynomially many presentations in boundedly many variables, each with polynomially many equations of polynomial degree, and with polynomial matrix entries of polynomial degree. Each must give only family members. Every member must occur locally after a possible finite coefficient extension, as in Section~\ref{sec:short}. The universal quotient rings and the fixed-variable ideal membership bound there compute exactly the required spaces, without deciding rational solubility.

\subsection{Bounded image in a large kernel}

For one layer $D$ and its $W$ let $U$ vary among invertible matrices between the two copies of $W$. In chosen bases write $L(U)z=0$ for the equations on two \textbf{linear} maps $G,H$ respecting the flags in the forward direction, namely
\[
 H A(s)=C(Us)G\qquad(s\in W),
\]
where $C=A$ or $B$, and $z$ lists the entries of $G,H$. Write $\pi z$ for the induced matrix on the selected quotient, using linear coordinate extraction in adapted bases. Use flag-compatible variables or impose the flag zeros explicitly.

Let $r$ be the rank of $L(I)$ in the self problem and $d$ the dimension of $\pi\ker L(I)$ there. Thus $d\le b$. In either problem take as family all invertible matrices $x=\pi z$ arising from these equations for some $U$, subject to two more conditions.

\begin{enumerate}
\item $L(U)$ has split rank $r$ locally, meaning that over each local ring it is equivalent to a matrix with $r$ diagonal ones and all other entries zero.
\item The map $\pi$ on its kernel has split rank $d$ locally.
\end{enumerate}
These are conditions on the auxiliary family, never tests of the unknown comparison. The self identity belongs. For an actual comparison $(f,g,h)$ from source to target, the substitutions
\[
 U\longmapsto f|_W U,\qquad (G,H)\longmapsto (gG,hH)
\]
are invertible on the variable spaces and carry the equations to each other by invertible changes of coordinates on the equations. They carry the projected matrix to $a x$ where $a$ is the actual induced layer map. Both split ranks are preserved, also after any base change. This proves the required bijection. The other diagonal blocks of $G,H$ are allowed to be singular.

Here is how to obtain the short presentations, even with an unbounded kernel. Use the two indeterminates and polynomial matrices from Section~\ref{sec:short}, writing $L=L(U)$,
\[
 \Delta=\det(P L Q),\qquad D_*=\Delta I-Q\operatorname{adj}(P L Q)P L .
\]
Use $\Delta=1,D_*=I$ at rank zero. Impose invertibility of $\Delta$ and the equations $L D_*=0$. Then $L=LQ(PLQ)^{-1}PL$ has split rank $r$ since $PLQ$ is invertible. Moreover $D_*/\Delta$ projects onto the kernel. Consequently the projected columns $C_*=\pi D_*$ span exactly the desired image.

Impose vanishing of all $(d+1)$-minors of $C_*$ and invert one $d$-minor, using all choices in separate presentations. Since $d$ is bounded there are polynomially many equations and choices. The minor conditions give exactly split rank $d$ on this chart by ordinary pivoting. They apply to the restriction to the kernel because the projection splits off its complement. Take $x$ to be an arbitrary combination of the $d$ selected columns, using $d$ new coefficients, and impose invertibility of $U,x$. All unit tests together require only one inverse variable. Thus every presentation yields a member.

Conversely, locally at any member the two polynomial compression matrices can be chosen after a sufficiently large coefficient extension so that $\Delta$ is a unit. This is the echelon leading-term argument of Section~\ref{sec:short} applied over the residue field. Split rank then gives $LD_*=0$. Some projected $d$-minor is a unit and its columns give all possible $x$ locally. This proves coverage. The number of variables stays bounded even if most of the kernel was discarded. The substitution construction now forces the determinant of each $g_i$ and $h_j$ on the corresponding layer.

\subsection{Recovering the remaining determinant}

Order the blocks $\operatorname{Hom}(X_i,Y_j)$ by increasing $j$, breaking ties by decreasing $i$. In adapted coordinates their partial sums form a flag on $\operatorname{Hom}(X,Y)$ for the action $M\mapsto h M g^{-1}$. Indeed upper block triangular matrices on the left decrease the row index and those on the right increase the column index. On the indicated quotient the map is $M\mapsto h_j M g_i^{-1}$.

Intersect the flag with $A(V)$. The resulting quotient for block $(i,j)$ identifies with a computable subspace $D_{ij}\subseteq\operatorname{Hom}(X_i,Y_j)$ by projection. A comparison carries it to its counterpart by precisely the displayed map. Discard zero layers and reject unequal dimensions.

For this quotient take the product of the \textbf{two} short presentation lists for the layers $X_i,Y_j$. Call their invertible matrices $x,y$. Require
\[
 M\longmapsto y M x^{-1}
\]
to carry the source $D_{ij}$ onto its counterpart. This uses linear containment equations in the transformed entries and a unit determinant on the restricted map, using any fixed left inverse to the target basis inclusion to read the matrix. Inversion uses an adjugate and an inverse variable. Retain the matrix of this restriction as the family output. The product list still has polynomial length and a bounded number of variables per presentation. Coverage holds by making both local choices after one sufficiently large field extension. Restriction and all its equations commute with that base change.

The self family contains the identity. Under an actual comparison replace $x,y$ by $g_i x,h_j y$. This multiplies the output on the left by the actual map on the quotient, and the inverse substitution works as well. The substitution construction therefore forces this determinant too. We did not need a common auxiliary solution across different blocks. The original comparison remains a single triple throughout.

Pull the intersected flag back to $V$ via $A$. For each of the three spaces multiply its quotient determinants and the target-to-source ratio of determinants of adapted frames lifting the chosen quotient bases. This gives $\det f,\det g,\det h$ in the original coordinates. There are at most $\dim X\dim Y$ block calculations. Monomial equations use multiplication, inversion and repeated squaring on based lines. The Proposition~\ref{pr:pack} finishes the reduction. In trilinear convention the product is $\det f\det g/\det h$.

\section[Radical filtration]{The radical filtration and its cost}\label{sec:radical}
The algorithmic task here is to find the radical of a matrix algebra. Full structure computation over finite fields is a different and more expensive requirement in some deterministic models \cite{Ronyai,IQ}. We use only radical extraction. For context see Ivanyos's treatment by characteristic-polynomial coefficients \cite{Iv}. Here is a proof in the representation needed for this paper.

\begin{prop}\label{pr:radical}
Let $R$ be a unital subalgebra of $\End_k(D)$ given by a basis. A basis of its Jacobson radical can be found deterministically in time polynomial in $\dim D$ and $\log q$.
\end{prop}
\begin{proof}
Write $p=\operatorname{char}(k)$, and start with the left ideal $L=R$. For $x$ in a basis of $L$ form
\[
    d_x(t)=\det(I+t x\mid D).
\]
If every polynomial is constant, stop. Otherwise let $a$ be the smallest positive index of a nonzero coefficient found, and write $\Phi(x)=[t^a]d_x(t)$. Replace $L$ by the subspace of $x\in L$ satisfying
\[
        \Phi(yx)=0 \quad\text{for each }y\text{ in a basis of }R.
\]
We verify the use of linear algebra in this rule and the stopping test.

Extend scalars just for the proof to an algebraic closure. The quotient of the extended algebra by its radical is a product of matrix algebras by the structure theorem for finite-dimensional algebras \cite{Lam}. Let $m_i$ be the multiplicity on a composition series of the extended $D$ of the simple module from component $i$. All $m_i$ are positive. Indeed the ideal killing all the composition factors lowers the composition flag strictly, so it is nilpotent by faithfulness. Its image in the displayed product is therefore zero. If some component were missing, the inverse image of that component would be contained in the ideal, a contradiction.

With $x_i$ denoting the corresponding matrix in the quotient we have
\[
        d_x(t)=\prod_i\det(1+t x_i)^{m_i}.
\]
The image of the extended $L$ is a product of left ideals by multiplication with central idempotents. Call a component active if the corresponding left ideal is nonzero. It contains a matrix of nonzero trace, since one can left multiply a matrix with a nonzero entry by a matrix unit to read that entry as trace.

If there is an active component put $e=\min_i \nu_p(m_i)$ over the active components. By Frobenius the first possible positive coefficient on $L$ is at $p^e$. It is
\[
       \sum_{\substack{i\text{ active}\\ \nu_p(m_i)=e}}
             (m_i/p^e)\operatorname{tr}(x_i)^{p^e}.
\]
It is nonzero as a function, using a single active component of minimum valuation. It is additive and scales by $p^e$-th powers, so some member of the original basis witnesses nonvanishing. This proves $a=p^e$ and verifies that the stopping test has no false positives. If there are no active components, all polynomials are constant.

In the nonconstant case, applying inverse Frobenius $e$ times to the coefficient makes each displayed equation linear in $x$ and also linear in $y$ separately. It suffices to test the stated basis and the next space is again a left ideal, since the test holds for arbitrary left multipliers. It is strictly smaller by taking $y=1$. No radical member is lost, since any left multiple of a radical member is nilpotent. At termination all $yx$ with $x\in L,y\in R$ are nilpotent by the composition series calculation. Hence $1-yx$ has an inverse in $R$ by a finite geometric sum. The radical criterion gives $L=\rad R$.

There are at most $\dim R$ decreases. Determinants in one variable have degree at most $\dim D$ and are computable by polynomial arithmetic. Inverse Frobenius over $k=\kk_{p^f}$ is raising to $p^{f-1}$, taking polynomial time by repeated squaring. This proves the bit bound.
\end{proof}

\subsection{Proof of Theorem~\ref{th:first}}

For one matched $W$ of bounded dimension let $R$ be the algebra of ordered endomorphisms before imposing flags and let $J$ be its Jacobson radical. \textbf{It suffices that $\dim(R/J)$ be bounded.} Take the flags of powers $J^aX,J^aY$ in increasing order, removing repetitions. Conjugation by any comparison carries $R$ and its radical onto their counterparts, even though the basis of $W$ may move. All members of $R$ preserve these flags and their actions on each layer factor through $R/J$. Thus the theorem applies. Radical computation is deterministic in bit-polynomial time here by Proposition~\ref{pr:radical}. Specifically, that proof uses only a faithful matrix algebra and a basis for the radical step. Its inverse Frobenius operations, matrix spans and characteristic coefficients cost polynomial time in the field description even for large characteristic.

For this consequence injectivity of $A$ can be omitted. Quotient the label space by its kernel, use the image of $W$, and first match kernel dimensions and dimensions of intersections with $W$. The ordered algebra is unchanged. Choose sections adapted to $W$ on each side. All quotient comparisons lift, and for a nonzero kernel the kernel determinant can be any unit by a diagonal map in adapted bases. Thus one additional free line and the known frame ratio account for the missing determinant.

\subsubsection{Example with large layers and large radical}

For integers $a,m\ge2$ put $n=am+1$. On $X=Y=(k^a\otimes k^m)\oplus k$ take a five-dimensional marked slice span consisting of the identity and the following four maps, extended by zero on the last line.
\[
 I_a\otimes I_m,\quad J_a\otimes I_m,\quad J_a^t\otimes I_m,\quad I_a\otimes J_m ,
\]
where $J_s$ is the nilpotent Jordan block. Complete to any $n$-dimensional slice space. The identity equates the two endomorphisms of an ordered pair and the projection separates the last line. The two shifts on $k^a$ generate every matrix unit, by first making an endpoint projection from their product and then shifting it on either side. The commutant of $J_m$ consists of its polynomials since a cyclic vector determines a commuting operator. Hence
\[
 R\simeq k[t]/(t^m)\times k .
\]
Its dimension is $m+1$ and the radical filtration has layers of dimension at least $a$ on the main summand. The semisimple quotient has dimension two. Both parameters can tend to infinity even at prime sides, by choosing for each $m$ a prime $n>m^2$ congruent to one modulo $m$ by Dirichlet's theorem. For any fixed finite field the primes can also be taken larger than its cardinality.

The example uses a marked subspace. The general unmarked conclusion requires an intrinsic way to obtain the flags and subspaces. Neither scalar pair adjoints for the full tensor nor primality of its side supplies that step by this proof.

\section[Moving tuples]{Recovery from moving tuples of slices}\label{sec:moving}
This is a one-query version of Theorem~\ref{th:layers} in which no selected slice span needs to be invariant. The source may use linear combinations over an extension field, even if the tensor comparison is over the ground field. The input field $k$ is any explicit finite field.

Use an injective pencil $A:V\to\operatorname{Hom}(X,Y)$, and optionally matched flags on $X,Y$ as in the layer theorem. The flags may be trivial. For any layer $D$ of either flag take a tuple $s=(s_1,\ldots,s_l)$ of source labels. Write
\[
 b_D(s)=\dim\im\big(R(\langle s_1,\ldots,s_l\rangle)\longrightarrow\End(D)\big).
\]
The length of a tuple can be polynomial. Repetitions or dependencies are allowed.

\subsection{A family of tuples}

\begin{thm}\label{th:moving}
Suppose that for each layer we have, on each side, a list of polynomially many polynomial parametrizations of tuples of labels. Each parametrization uses at most a fixed number of variables and has polynomial degree. The following conditions suffice.

\begin{enumerate}
\item Every actual comparison carries the union of images for the source to the union for the target, over every commutative coefficient algebra after scalar extension. The inverse also carries the images back. No correspondence of individual parametrizations is required.
\item For each layer some source tuple in its family has $b_D(s)\le b$ for a fixed constant $b$, even if this happens only over an algebraic closure at a generic point of one parametrization. More precisely, we require either a supplied such tuple with parameter values over an explicit extension of polynomial degree, or the bound at the generic point of at least one parametrization.
\end{enumerate}
Then arbitrary joint determinant prescriptions reduce deterministically in polynomial time to one ordinary three-tensor comparison over $k$. The time includes the bit length of the field. The families may differ between layers.
\end{thm}
For the generic option, the two ranks needed to determine $b_D(s)$ are the rank of the ordered linear system $L$ on $(u,v)$ and the rank after appending the entries of the layer projection $\pi$. Their difference is $b_D(s)$, by comparing nullities. Nonzero maximal minors witnessing both generic ranks have product of polynomial degree. Larger minors vanish identically. A grid longer in each coordinate than this degree contains a simultaneous witness, by successive univariate root bounds. Enumerate such grids for all parametrizations and retain any successful tuple. The number of parameters is bounded. If the field is small, construct an extension of polynomial cardinality by testing monic polynomials for irreducibility. The grid can be the same for all layers.

Fix this source tuple. For $C=A,B$ use the linear equations on flag-compatible maps
\[
 H A(s_i)=C(t_i)G\qquad(1\le i\le l)
\]
for any tuple $t$ in the family for $C$. Impose the two local split ranks from Section~\ref{sec:layers}, using self ranks at $t=s$. The layer outputs are again the invertible projected matrices. The identity belongs to the self family. For any actual comparison $(f,g,h)$ over $k$ the change
\[
 (t,G,H)\longmapsto (ft,gG,hH)
\]
gives the required bijection of families over all coefficient algebras. In particular $f$ is never required to preserve the chosen tuple. The determinantal charts in that proof apply separately after each substitution for $t$. The number of variables remains bounded and degrees remain polynomial. Use Section~\ref{sec:layers} to force the actual determinants of the layers and of the blocks of the label filtration.

Here are field details for this argument. The two layer families for a block have to be used over a common coefficient algebra. For grid points a single field suffices. For separately supplied fields use their tensor product over $k$, a product of finite fields. To avoid field factorization use this product as the coefficient algebra throughout the block calculation. All ranks used to compress either kernel come from the supplied point over its own field and remain split upon extension. In the family construction for the block use the full list of substituted presentations over the tensor product. Ideal membership is checked by the same degree bound on each field component, hence by one linear system over the product. For the quotient spaces of polynomials in the block matrix entries, take \textbf{only the span over $k$} of the substituted coordinate monomials, representing coefficients in a $k$-basis of the product. This last convention works for a single extension as well.

To justify that convention, use the family of all block outputs over commutative algebras over the coefficient product. The relevant transformations are by actual block maps over $k$. The subspaces of relations on polynomials with coefficients in $k$ are therefore respected in both directions, and identity evaluation still detects a nonzero determinant. For local coverage one can reason separately in each field component, since every algebra over the product is the product of its idempotent parts. The determinant must be expressed in the $k$-span computed by successive multiplication. Indeed its formal expansion is a $k$-linear combination of monomials. Its substituted values are computable directly in polynomial time, for instance by the division-free characteristic polynomial algorithm, or by interpolation in the boundedly many parameters over a sufficiently large scalar extension. Thus neither a common compositum for all layers nor a choice of field factors is needed.

\subsection{Two concrete sources}

\textbf{Unordered subspaces.} Suppose a polynomial list of subspaces of labels, each of bounded dimension, is permuted as a set by comparisons. Use tuples of a constant number of independently chosen vectors, each from any subspace in the list. All products of the corresponding linear parametrizations form a polynomial list. The requirement over commutative algebras follows from the actual permutation of the subspaces. This includes projective points without enumerating their scalar multiples. If such a tuple contains an invertible slice and the normalized matrices of its other members have bounded-dimensional common centralizer, the hypotheses on both slots hold for trivial flags. Indeed the invertible slice determines one endomorphism from the other. To find this case one may take bases of the selected subspaces instead of searching for the individual vectors, since adding ordered equations only decreases the image dimension.

\textbf{Veronese coordinates.} Suppose on the two sides there are polynomially many projective Veronese subvarieties, matched as a set, in the projective label space, specified by linear embeddings of their monomial coordinate spaces. One can match the ambient subspaces and the spaces of formal quadratic relations there. The underlying number of variables per variety is bounded, and the degrees can grow. Take tuples of a bounded number of scalar multiples of the monomial vectors. The projective argument of Section~\ref{sec:ver} shows that actual linear maps preserving the given data act on the parametrizations by invertible linear substitutions and scalar multipliers. The identities are polynomial, hence valid on all coefficient algebras. This uses formal quadratic relations even when the base field is too small for rational points to detect them. No span of the chosen points has to be fixed.

For unmarked inputs these collections and coordinates have to be recoverable in polynomial time and respected by every actual comparison. They are extra hypotheses. Small ordered endomorphism algebra at one arbitrarily chosen tuple by itself does not establish the reduction.

\subsection{An application with arbitrarily many matched lines}\label{sec:lineexample}

Here is an application of Theorem~\ref{th:moving} that can use a different tuple at each quotient even though no ordering is placed on the individual lines of slices. It also illustrates how the extra markings are represented by tensors.

Let the label space $V$ be the direct sum of lines forming a given unordered collection $\mathcal L$. Let $X,Y$ have corresponding flags of length $a$. Say that a block is visible on the diagonal if every slice sends the $i$-th filtration subspace of $X$ into that of $Y$, so that the map
\[
             A_i:V\longrightarrow\Hom(X_i,Y_i)
\]
on the two $i$-th quotients is defined. Suppose this holds at every position and $A$ is injective. The maps between different filtration levels can be arbitrary subject to this triangularity. Assume that for every $i$ there are at most $w$ lines of $\mathcal L$ such that the induced maps $A_i$ on those lines have ordered endomorphism algebra of dimension at most $b$.

\begin{cor}\label{cor:lines}
Under the preceding hypotheses all simultaneous determinant equations reduce to one ordinary tensor comparison. The dimensions of $V,X_i,Y_i$ and the number of quotients can all grow.
\end{cor}
\begin{proof}
Use all ordered tuples of at most $w$ lines, with an arbitrary scalar on each selected line. This gives polynomially many parametrizations. They are permuted as families by an actual comparison, since each matched line is carried to another by a nonzero scalar. This continues to hold over every coefficient algebra. Choose a nonzero representative on each of the selected source lines. The projected endomorphism image for $X_i$ lies in the projection onto the first factor of the ordered algebra on the indicated diagonal block, because the original endomorphisms preserve the flags. The argument for $Y_i$ uses the second factor. Testing possible source tuples is polynomial by the bounded length and the linear equations on each block.

To represent the unordered collection, introduce the coordinate algebra $k^{\mathcal L}$ with its bilinear multiplication. Its isomorphisms permute the primitive coordinate idempotents, as follows either from the primitive ideals of the product or directly from the $0,1$ entries of idempotents. Mark the inclusion of the subspace
\[
        \bigoplus_{\ell\in\mathcal L} k e_\ell\otimes\ell
               \ \subseteq\ k^{\mathcal L}\otimes V .
\]
The resulting test is exactly equality of the unordered collections after transport. Every permitted original map induces the required permutation. Thus all the auxiliary data are allowed in Proposition~\ref{pr:pack}, and Theorem~\ref{th:moving} applies.
\end{proof}

For a concrete example let all $X_i,Y_i$ have dimension $r\ge2$. Use $3a$ label axes and specify on diagonal block $i$ the three matrices $I_r,J_r,J_r^t$ at positions $3i-2,3i-1,3i$, zero on the other axes. Here $J_r$ is the nilpotent Jordan block. Lower filtration terms of each slice are free. The diagonal data already imply injectivity. The three ordered matrices have only simultaneous scalar endomorphisms by the shift and endpoint argument of Section~\ref{sec:radical}. We may use $w=3,b=1$ while increasing both $a$ and $r$. At zero lower terms the full ordered algebra subject to the flags contains independent scalars on the different diagonal pairs and hence has dimension at least $a$. Thus it is genuinely the individual quotient bound that the argument uses. This example is a problem with markings. It adds no claim that the given line set can be extracted from an arbitrary triangular pencil.

\subsection{Why auxiliary families can be larger than the true family}

Let $D,E$ be two quotients and let $I\subseteq\Hom(D,E)$ be a prescribed block subspace. For a fixed source and varying target write $\mathcal X,\mathcal Y$ for the two families of invertible projected maps. They can be obtained from different source tuples. At an auxiliary point $(x,y)$ the test is
\[
         y I x^{-1}=I'.
\]
It is enough to check containment and an invertible matrix on the selected basis, by using the quotient map by $I'$ for containment and a left inverse for the target inclusion. Over a commutative ring, this argument uses the exhibited inverse of the restricted matrix. A pointwise dimension count over residue fields without the containment equations would give insufficient control over nilpotents.

If $(a,b)$ is the actual movement then
\[
          (by) I (ax)^{-1}= b (y I x^{-1}) a^{-1}
\]
when source-to-self auxiliary maps are used on the left of the test. Thus multiplication by the actual movement gives the correct formula even if $x,y$ cannot occur together on any pencil. This explains why imposing a common auxiliary tuple in the proof would unnecessarily raise the dimension of the presentation. The target system still contains maps $a,b$ on the actual quotients, forced by the original comparison. Selecting a point of the auxiliary family is never an existential requirement in that system.

\section[Growing radical]{An unmarked family with growing radical}\label{sec:family}
Theorem~\ref{th:layers} applies to the following family of unmarked cubes over every finite field. The side $n$ can be any integer at least $192$, including every prime in this range. All three determinant coordinates can be prescribed in a single ordinary tensor comparison, even when $n$ divides the multiplicative group order. Every individual contraction is singular in every mode and all three pair adjoints are scalar, over every extension field. The recovered small slice space has an ordered endomorphism algebra of dimension tending to infinity.

The construction uses the shifted rectangular blocks of Section~\ref{sec:smallfamily}. The multiplicities, the nilpotent actions, and the use of maximum deficiency allow growing radical length and growing quotient dimensions together.

\subsection{The slices}

Put $m=\lfloor\sqrt{n/3}\rfloor$ and $s=n-2m^2-2m-1$. Thus $m\ge8$, $s\ge m^2-2m-1\ge8$. Use the following row of spaces for each block, with the position index first and multiplicity index second.

\begin{center}
\begin{tabular}{cll}
\toprule
Block&Input&Output\\
\midrule
$A$& $k^{m+1}\otimes k^m$ & $k^m\otimes k^m$\\
$C$& $k^{s+1}$ & $k^s$\\
$B$& $k^m\otimes k^{m+1}$ & $k^{m+1}\otimes k^{m+1}$\\
\bottomrule
\end{tabular}
\end{center}

Write $X_0,Y_0$ for the sums on $A,C$ and $X_1,Y_1$ for the spaces on $B$. Thus total input $X$ and output $Y$ have dimension $n$.

For $r\ge2$ let $D_0,D_1:k^{r+1}\to k^r$ delete the last and first position respectively, and let $E$ be the rectangular matrix with sole one at position $(1,1)$. Use the appropriate $r$ on each block. With $J_t$ the single nilpotent Jordan block of size $t$, take the following independently supported matrices.

\begin{enumerate}
\item On $A$ take $D_i\otimes I_m,D_i\otimes J_m$ for $i=0,1$.
\item On $C$ take $D_0,D_1$.
\item On $B$ take $D_i^t\otimes I_{m+1},D_i^t\otimes J_{m+1}$ for $i=0,1$.
\end{enumerate}
Add \textbf{one} diagonal block matrix with entries $E\otimes I_m,E,E^t\otimes I_{m+1}$ respectively. Call the resulting span $W$. The eleven displayed generators are independent by their positions and multiplicity matrices.

In the block from $X_1$ to $Y_0$ allow row and column positions only in $\{2,4,6\}$, with all multiplicity indices. Take any $(n-11)$-space $S$ of these matrices containing all maps supported at row position two in both output blocks and column position two in the input block. This is possible since
\[
 (m+1)^2\le n-11\le 9(m+1)^2
\]
by $3m^2\le n<3(m+1)^2$. Take the tensor to be the inclusion of $V=W\oplus S$ into $\operatorname{Hom}(X,Y)$. No choice of basis in any of the three spaces is prescribed to the comparison.

The slices have no common input kernel and their images span $Y$, by the two deletions and the two inclusions. Thus the tensor is concise. Each slice sends $X_0$ into $Y_0$ of smaller dimension. A contraction at a fixed input or output covector has rank at most $11+3(m+1)<n$ by separating the contributions of $W$ and $S$. This proves all the singularity assertions.

\subsection{Intrinsic recovery}

The deficiency of $U\subseteq X$ is $\dim U-\dim VU$, where $VU$ is the span of the joint images. The \textbf{unique} subspace of maximum deficiency is $X_0$, with deficiency $m+1$.

For a deletion pair of multiplicity $t$, each deletion has kernel dimension $t$. Deficiency $t$ requires both end position spaces in the subspace and equality of its two deletion images. Starting from the full first position space, matching the two images then forces the second position space, and so on. In detail, a vector mapping by deletion of the first position to a given vector supported at position $i$ is that vector at position $i+1$ plus an arbitrary first-position vector, which can be subtracted. Thus equality requires the whole input block. For the two inclusions a nonzero subspace strictly increases dimension in the joint image, since the first occupied position differs between the two images.

Apply the deletion bounds to the projections of $U$ on $A,C$ and the inclusion bound to its projection on $B$. The images for these three pairs are independently available in disjoint output blocks, and the sum of projection dimensions is at least $\dim U$. Hence equality at $m+1$ needs zero projection on $B$, both other projections full and their dimensions summing to $\dim U$. This yields exactly $X_0$, which attains the bound even for the full slice space. The argument works over all extensions.

Use \cite[Theorem 1.5 and its proof]{IQS} to obtain a subspace of maximum deficiency. The algorithm supplies a matching blow-up rank certificate and shrunk subspace. If necessary work over an extension large enough for the polynomial field-size bound, obtainable by enumeration when the base field is small. Uniqueness gives descent by reduced echelon coordinates. Recover $Y_0=VX_0$. The slices killing $X_0$ with image in $Y_0$ form precisely $S$, since the diagonal restrictions of $W$ together determine its coefficients.

Consider all triples $p,q,D$ satisfying
\[
 qM-Mp=D(M),\qquad M\in V,\quad D\in\operatorname{End}(V).
\]
Both $p,q$ are block diagonal on the three displayed blocks. To see this, use a generator supported on a single block. A right off-diagonal block gives the compositions with $p$ in the corresponding block row, and a left off-diagonal block gives compositions with $q$ in the corresponding block column. They do not cancel at an off-diagonal position. Outside $S$ these compositions vanish, and the common kernels are zero and joint images full on each block. In the positions of $S$, both deletions of the relevant block of $p$ must have row support in $\{2,4,6\}$. This forces zero because the set has no consecutive positions and omits the endpoints. The same argument on columns against the two inclusions forces the corresponding blocks of $q$ to vanish.

Thus every $D$ preserves $W$ and $S$. The projection onto $S$ along $W$ occurs by taking $p,q$ to be the projections onto $X_0,Y_0$. Hence $W$ is the unique complement invariant under all these $D$. Solve linear equations for a projection with image in $S$, identity on $S$, commuting with every $D$. Its kernel recovers $W$. Indeed commuting with the displayed projection forces it to vanish on $W$. All data are intrinsic. For a source in this family any failure of the required tests on an arbitrary target rules out comparison, since an isomorphic target has all these properties.

\subsection{The two algebras and the idealizers}

The ordered endomorphisms $qM=Mp$ for $M\in W$ are block diagonal by the same argument with zero right side. On a deletion pair of multiplicity $t$ the overlapping block rows imply the same multiplicity matrix on every position in input and output. Explicitly the first $r$ block rows of $p$ are $[q\ 0]$ and the last $r$ are $[0\ q]$. Equality on the overlap makes all off-diagonals zero and the diagonal constant. Use transposition for inclusions. The extra generators with $J_t$ require the multiplicity matrices to commute with it, hence to be polynomials in it by cyclicity. The combined endpoint matrix adds no condition. Thus
\[
 R(W)\cong k[J_m]\times k\times k[J_{m+1}].
\]
Its dimension is $2m+2$ and its semisimple quotient has dimension three. Its radical has nilpotence index $m+1$. The nonzero deeper layers on the repeated blocks have position dimensions growing with $m$. The radical consequence of Section~\ref{sec:radical} therefore gives the asserted one-query reduction.

For ordered endomorphisms of all slices, the complete rectangle at position two forces all multiplicity matrices to be one common scalar. Indeed if $P M=M Q$ for every rectangular matrix $M$, applying this to each matrix unit gives scalar matrices with equal scalars. This verifies one pair adjoint.

For the other two consider the right and left idealizers of $V$. These give the remaining pair adjoints because the slice inclusion is injective. If $Vp\subseteq V$, then $p$ is block diagonal by the recovery argument above with $q=0$. Products of a single-block generator with $p$ cannot involve the combined endpoint generator, since on another block its endpoint is independent of the separate generators. On a deletion block the first $r$ block rows of $p$ therefore have coefficients $P,Q$ in positions $(i,i+1)$, and its last $r$ block rows have coefficients $P',Q'$ in the corresponding positions in their own numbering. Overlap forces $P=Q'$ and $Q=P'=0$. Thus $p$ acts by a constant multiplicity matrix in the span of $I,J_t$ on repeated positions, or by a scalar on $C$. On the inclusion block use the inclusion with zero last row, which excludes the other shift in its product with $p$, giving the same conclusion. On each repeated block multiplication also by the $J_t$ generator forces the coefficient of $J_t$ in this multiplicity matrix to vanish since $I,J_t,J_t^2$ are independent. The combined endpoint generator equates the three scalars. For the left idealizer transpose the single-block calculations, interchanging deletions and inclusions and replacing $J_t$ by its transpose. This proves the remaining claims, including geometric scalarity.

\section[Alternating restrictions]{Product recovery from alternating restrictions}\label{sec:pf}
In some examples only the product is needed. We use two identities for Pfaffians, including the divided polynomial for an alternating three-form familiar from the resonance literature \cite{CS,Suciu,Suciu3}. All sign conventions are given explicitly. Standard polynomial Pfaffian identities and minor formulas can also be found in \cite{Knuth}. We refer to formal nonvanishing in the polynomial ring, including when all rational evaluations vanish.

Let $k=\mathbb F_q$ be explicitly presented, with no restriction on characteristic. Write $T$ for a trilinear form on three ordered spaces $X_i$ and use the convention
\[
 T'(g_1 x,g_2 y,g_3 z)=T(x,y,z).
\]
Put $X=\bigoplus_i X_i$, $G=\bigoplus_i g_i$ and $Z=\det G$. Our goal is to test for a comparison with given nonzero $Z$ by one ordinary three-tensor comparison over the same field. On cubes of side $n$ coprime to $q-1$ the test $Z=1$ is equivalent to three determinant-one restrictions. The unique $n$-th roots of the inverse determinants have product one, so one may multiply the three maps by these roots. This includes prime sides not dividing $q-1$.

\textbf{Results.} We give a deterministic polynomial-time many-one reduction when the formal rank tests below succeed. One test uses an odd-dimensional alternating pencil of generic corank one, with no square-root ambiguity. Another uses an alternating pencil on a subspace with a determinant correction on the quotient. The tests can work when every contraction in every mode is singular even geometrically. The final subsection gives such unmarked prime-sided cubes with scalar pair adjoints over every extension. The unrestricted reduction in \cite[Question 1.9]{Chen} remains open.

\subsection{Two polynomial identities}

Let $\Omega_T$ be the alternating three-form on $X$ obtained by putting $T$ on the ordered triple of distinct summands, extending by alternation and putting zero on repeated summands. There is no division by a factorial. Thus $G^*\Omega_{T'}=\Omega_T$. Set $A_T(v)=\Omega_T(v,-,-)$.

\textbf{Odd case.} Suppose $\dim X=2m+1$. In the concatenated bases let $b_i(v)$ be $(-1)^{i-1}$ times the Pfaffian after deleting row and column $i$ from $A_T(v)$. There is a homogeneous polynomial $P_T$ of degree $m-1$ with
\[
 b(v)=P_T(v)v,\qquad P_{T'}(Gv)=Z^{-1}P_T(v). \tag{P1}
\]
Indeed for any alternating matrix $A$ of this size,
\[
 A b(A)=0,\qquad b(H^t A H)=\det(H)H^{-1}b(A)
\]
for invertible $H$, writing $b(A)$ for the same minor vector. In characteristic zero these follow by identifying the divided $m$-th exterior power of the two-form with contraction of the coordinate volume form by $b(A)$. They are integral polynomial identities using the adjugate on the right, hence hold also in small characteristic. Since $A_T(v)v=0$, over the rational function field either $b=0$ or the radical is the line through $v$. Thus $b_i v_j=b_j v_i$ identically. Coprimality of distinct coordinate variables gives a common polynomial quotient. This proves (P1).

Choose a polynomial-time intrinsic subspace $Q\subset X$ carried to its counterpart by every comparison. Use (P1) if $P_T|_Q$ is formally nonzero. For $Q\ne0$ this is equivalent to some principal minor of order $2m$ being formally nonzero on $Q$.

\textbf{Even restriction.} Suppose a polynomial-time intrinsic subspace $W\subset X$ has positive dimension $2m$ and $\Omega_T|_{W^3}=0$. Put $Q=X/W$. In a fixed basis on $W$ form
\[
 A_T^W(v)=\Omega_T(\tilde v,-,-)|_{W\times W},\qquad
 P_T(v)=\operatorname{Pf} A_T^W(v).
\]
Here $\tilde v$ is any lift of $v\in Q$. For induced maps $G_W,B$ on $W,Q$, respectively, Pfaffian congruence gives
\[
 P_{T'}(Bv)=(\det G_W)^{-1}P_T(v). \tag{P2}
\]
Require $P_T$ formally nonzero. It also suffices to work on any intrinsic subspace of $X/W$ where this polynomial remains nonzero. The determinant on the full quotient must also be accounted for.

In (P1) write $B$ for $G|_Q$. In either case the identity on the parameter space has the form $P_{T'}(Bv)=\delta^{-1}P_T(v)$ where $\delta$ is the desired determinant in (P1) or the determinant of the large subspace in (P2).

\subsection{One ordinary comparison}

\begin{thm}\label{th:pfa}
For a fixed bound on $\dim Q$ in either case, and on the full quotient dimension in (P2), the product test reduces deterministically in polynomial time to one ordinary comparison.
\end{thm}
Indeed compute the coefficients of both polynomials by alternating elimination over a fixed-variable polynomial ring. After eliminating any nonsingular principal submatrix, each remaining entry is up to sign the Pfaffian after adding two indices divided by the Pfaffian on the eliminated indices. This follows by the same elimination on that minor. Store entries multiplied by the current Pfaffian and use exact polynomial division at each pivot. All degrees remain polynomial. In (P1) divide a minor Pfaffian by the corresponding nonzero coordinate linear form.

Include all subspace and quotient maps in a named tensor system. If $P$ has degree $s$, force the action on $\operatorname{Sym}^s(Q^*)$ by the successive multiplications. They span, even in small characteristic, and all powers have polynomial dimension. Mark $P$ in this space tensored with the inverse of a line whose multiplier is $\delta$. This enforces exactly the displayed polynomial identity. Nonvanishing forces the correct multiplier. In (P2) also take the top exterior map on $X/W$ by successive exterior multiplications. Multiply the two line multipliers with the target-to-source ratio of the determinants of the adapted frames in $X$. This gives $Z$. Impose its desired value by marked vectors. Apply Proposition~\ref{pr:pack} with zero weights once. No restriction has been placed on the comparison except the determinant prescription.

\subsection{Many parameters with a small space of possible images}

\begin{thm}\label{th:pfb}
Allow an unbounded parameter space in Theorem~\ref{th:pfa} under the following conditions.

\begin{enumerate}
\item Polynomial-time linear equations give a unital algebra $R$ on the source parameters and a linear space $S$ from source to target parameters. For every actual comparison one has $BR=S$. For instance take the endomorphisms and intertwiners of any intrinsically attached list of ordered operators on the parameter space.
\item In a supplied or computed basis of the source parameters, the coefficient matrices of the alternating pencil have bounded rank except for a bounded number of them.
\item Over any extension field, $\dim Rv$ is bounded by a fixed constant for each vector $v$. It suffices instead to check this bound at the particular point selected below.
\end{enumerate}
In (P2) allow full quotient dimension $O(\log N)$ for dense input length $N$, so that its exterior powers still have polynomial cost. All bounds here have fixed constants. The conclusion is again one ordinary comparison.
\end{thm}
\textbf{Proof.} Select one point $v$ over an explicit extension $K/k$ where $P_T(v)\ne0$. For this use the determinant in (P2), or the list of principal minors from (P1), testing one at a time. Take $|K|$ larger than the matrix dimension plus one. If needed use an extension of minimal such degree, of polynomial cardinality, obtainable even by enumerating monic polynomials and trial factors. Specialize the bounded number of exceptional variables on a grid longer than the degree. For the remaining matrix use Matoya \cite[Theorem 1.1(i)]{Matoya} on identity testing of affine determinants with bounded coefficient ranks. Only the single-determinant case is needed. If some test succeeds in finding a nonzero polynomial, successively fix the remaining coordinates by the same grid and identity test. Substitution changes just the constant matrix. Thus this selection is deterministic and polynomial, including for a formally nonzero polynomial vanishing on every ground-field point.

Use the subspaces $R_K v$ and $S_K v$, where the subscripts indicate scalar extension. Every comparison maps the first onto the second, and the first contains $v$. Unequal dimensions rule out comparison. Hence we can restrict the polynomial identity to this pair of spaces and apply the construction of the bounded-parameter construction over $K$. In (P1) a target coordinate for division can be chosen separately. The use of one point with nonzero polynomial value is essential, since the whole small restriction could otherwise vanish.

Keep the actual comparison over $k$. Pin $K$ by a basis and require scalar extension of maps by the arrows $x\mapsto x\otimes e_i$ for a basis $(e_i)$ of $K$. All operations over $K$ are linear or multilinear data over $k$ after restriction of scalars. In particular the multiplier for $\delta$ is forced to be the extension of a ground-field multiplier by including a based $k$-line into the $K$-line. This is valid because every actual comparison has its determinant in $k$. This proves Theorem~\ref{th:pfb}.

The dimension constraint on the quotient in (P2) can be removed when $Q=X/W$ and $\dim R e_i=O(\log N)$ on a chosen basis $(e_i)$ of $Q$. Use the flag given by successive sums of $R e_i$ and, on the target, successive sums of $S e_i$ using those same source vectors. Although these flags need not be chosen canonically, $BR=S$ carries every source step onto the corresponding target step for every comparison. The source flag exhausts $Q$ since $R$ contains the identity. Each jump has dimension at most $\dim R e_i$. Reject any mismatch, mark the induced maps on successive quotients and use exterior powers there. Multiplication with the adapted basis corrections gives $\det B$ in polynomial size. In particular no quotient bound is needed under the uniform version of condition 3.

\subsection{Prime cubes with only singular contractions}

Here is an unmarked family for (P2). For $d\ge4$ let $n=4d+3$, in particular allowing primes in that progression. On three copies of $V=k^3\oplus H$ with $H=(k^2\otimes k^2)^{\oplus d}$ form an alternating $T$ by
\[
 T=e_1^*\wedge e_2^*\wedge e_3^*
      +\sum_{i=1}^3 e_i^*\wedge A_i .
\]
The $A_i$ are alternating two-forms on $H$ repeating the same block $d$ times. On one block take
\[
 A_1=J\otimes I_2,\quad A_2=J\otimes D,\quad A_3=J\otimes C,\]
\[
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 D=\begin{pmatrix}0&0\\0&1\end{pmatrix},\quad
 C=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Allow three independent arbitrary basis changes. All contractions are singular since before the changes the contracting vector itself is in the radical. On the other hand $T$ is concise. Indeed the restriction to two $H$ arguments first detects every nonzero label part by independence of the $A_i$, and $A_1$ detects every nonzero vector of $H$.

The pair adjoints are scalar even geometrically. A movable operator preserves $H$ because it cannot increase contraction rank. Indeed vectors in $H$ have rank at most six while a nonzero label part gives rank at least $2d$ on $H$ alone. On the quotient its action is scalar by testing the three-dimensional volume form on the label representatives. An operator movable for that form preserves each line by evaluating twice on the same vector. Testing a label and two $H$ arguments, using $A_1$, now gives the same scalar on $H$. Testing two labels and one $H$ argument kills any shifts into $H$, again by $A_1$. A pair of operators movable into each other must coincide by moving each to the third slot using alternation and applying conciseness.

Let $W$ be the sum of the three copies of $H$ inside $X$. We have $\Omega_T|_{W^3}=0$ and quotient dimension nine. Choose parameter $(e_1,e_2,e_3)$ in the three quotient spaces. In the three $H$ blocks the upper off-diagonal matrices of the resulting alternating form are $A_3,A_2,A_1$ in order $(12),(13),(23)$. This follows by the two signs from alternation in forming $\Omega_T$ and alternation of $T$ itself. Since each $A_i$ is skew the lower blocks are the corresponding same matrices. After removing the common invertible factor $J$, a kernel vector satisfies
\[
 C y+D z=0,\qquad C x+z=0,\qquad D x+y=0 .
\]
Thus $(CD+DC)x=0$, and $CD+DC=C$ is invertible even in characteristic two. This proves the formal nonvanishing in (P2).

For completeness the large subspaces can be recovered in deterministic polynomial time in arbitrary bases. In each mode the geometric rank-at-most-six locus is exactly a linear subspace of codimension three. Scan basis vectors, keeping a list independent modulo this subspace. To process $x$, ask if $x-\sum t_i v_i$ has rank at most six for the retained vectors $v_i$. The equations are the order-seven minors in at most three variables of degree at most seven. If no solution exists retain $x$. Otherwise the solution is unique even geometrically, by the independence invariant. It is rational by Frobenius, and gives a vector of the desired subspace. The vectors so obtained span it by triangular elimination.

These fixed-variable systems need no factorization. Reduce their linear span to constantly many equations. Gr\"obner elimination in a fixed number of variables at fixed input degree has bounded arithmetic cost independent of the field. For example with a degree order each new nonzero reduced remainder at most doubles the current degree bound and strictly enlarges the leading monomial ideal. The finitely branching tree of such leading monomial sequences has bounded height by the ascending chain condition. Test for the unit ideal. For a unique geometric solution the quotient is finite dimensional with a bounded monomial basis. Each coordinate multiplication has just one geometric eigenvalue, namely that coordinate. Its characteristic polynomial is a pure power of a linear polynomial. Recover the root by dividing out the characteristic power in the multiplicity, taking inverse Frobenius on coefficients and then using the next-to-leading coefficient. This proves the recovery claim.

More generally these same tests work whenever the geometric rank-at-most-six loci are linear of codimension three, their sum satisfies the vanishing condition and the nine-parameter pencil passes the Pfaffian test. The explicit examples show why individual singular contractions alone do not prevent determinant recovery on prime cubes. They do not give the missing nonvanishing or intrinsic-subspace argument for arbitrary prime cubes.

\section[Perpendicular filtration]{Product recovery by the perpendicular filtration}\label{sec:perp}
Let $K=\mathbb F_{2^m}$, $M=2^m-1$, in explicit finite-field coordinates. The extension degree may grow. We compare trilinear forms by three independent maps $P_i$, with
\[
 T_1(P_1x,P_2y,P_3z)=T_0(x,y,z).
\]
The extra test is $\prod_i\det P_i=d$ for any given $d\in K^\times$.

\begin{thm}\label{th:perp}
Suppose the inputs are concise and admit symmetric presentations by independent changes of bases. These changes need not be given. In a symmetric presentation $F$ on $V=K^n$ form the partial diagonal
\[
 B(v,w)=F(v,v,w).
\]
For $j\ge1$ let $b_j$ be the multiplicity of nilpotent blocks of length $j$ in the Frobenius pairing $B$, defined intrinsically below. For any fixed positive integer $A$ impose the test
\[
 b_j\le A\log_2(2+N)
 \quad\text{only for those }j\text{ with }\quad
 (-2)^j\not\equiv 1\pmod M,
 \tag{B1}
\]
where $N$ is the dense input length. Under this test the determinant product problem reduces deterministically in polynomial time to \textbf{one ordinary three-tensor comparison over the same field}. Recognition is deterministic polynomial time. No assumption is made on the centroid. For $\gcd(n,M)=1$ this gives the reduction for three arbitrary individual determinant prescriptions. This includes all prime sides not dividing $M$.
\end{thm}
In particular all lengths divisible by $2m$ have unrestricted multiplicity. The corank can grow linearly with the side, even at prime sides. The point is to bound the multiplicities at selected lengths. The restriction to symmetrizable tensors is substantive. The theorem leaves the unrestricted question of \cite{Chen} open.

\subsection{The filtration and its pairings}

The form $B$ is linear on the right and square-semilinear on the left, meaning that the left coordinates enter through their squares. Use the perpendicular filtration of Cheng \cite[Sections 3--4]{Cheng}, here for squaring over a finite field. We give the details required for the determinant formula. Let
\[
 U_{-1}=0,\qquad U_0=V,\qquad R=\{w:B(V,w)=0\},\]
\[
 U_{i+1}=\{v:B(v,U_i)=0\}\quad(i\ge0).
\]
The odd terms increase and the even terms decrease, with every odd term contained in every even term. This follows by alternating inclusions under the order-reversing operation. Their stable values $U_-,U_+$ satisfy $U_-\subseteq U_+$ and the induced pairing on $Q=U_+/U_-$ is nonsingular. Indeed it is well defined and has zero left radical by the recurrence. Define
\[
 (A_j,D_j)=
 \begin{cases}
 (U_j,U_{j-2})& j\text{ odd},\\
 (U_{j-2},U_j)& j\text{ even},
 \end{cases}
 \qquad X_j=A_j/D_j,\]
\[
 E_j=((A_j\cap R)+D_j)/D_j,\quad b_j=\dim E_j.
\]

These definitions are additive on orthogonal sums. On a block of length $l$ with ones on the superdiagonal and zero elsewhere, each successive difference $X_j$ for $j\le l$ is one-dimensional, represented by the $(l+1-j)$-th basis vector. The right kernel is the first line, so the only nonzero $E_j$ is $E_l$. A nonsingular summand contributes only to $Q$. This explains the terminology, and the proof uses no classification algorithm.

For every $j\ge1$ the pairing induces a perfect pairing
\[
 B_j:X_{j+1}\times (X_j/E_j)\longrightarrow K .
 \tag{B2}
\]
Indeed $A_{j+1}$ is the left perpendicular of $D_j$ and $D_{j+1}$ that of $A_j$. The right perpendicular of $A_{j+1}$ is $D_j+R$ by ordinary double annihilation after untwisting the left coordinates. This proves (B2) and the assertion on kernels. All spaces are found by linear algebra and inverse Frobenius. Only linearly many terms are needed since the $X_j$ and $Q$ are successive quotients of a single flag, and (B2) shows that the $X_j$ have nonincreasing dimensions.

\subsection{Three independent maps}

We use the following centroid argument. In brief, the centroid of a concise tensor consists of triples of endomorphisms whose applications to the separate arguments give the same form. It is a commutative algebra and in symmetric coordinates it acts by the same map on all three slots. Write $C$ for this algebra. An operator movable between two slots is movable between any two by symmetry. To recognize symmetric presentations, solve
\[
 T(x,u y,z)=T(y,u x,z)
\]
for maps from the first space to the second, and similarly to the third. In hidden symmetric coordinates each solution space is the regular centroid module, so a module isomorphism from the regular module supplies an invertible solution by taking the image of one. Check both maps and the resulting symmetry. Compute in symmetric coordinates henceforth, adjusting $d$ by the known changes of bases.

The centroid is computed by linear equations. To see the assertions just used, write $T_i(u)$ for insertion of $u$ in slot $i$. Conciseness makes $u\mapsto T_i(u)$ injective. For centroid triples $a,b$, insert $a_i b_i$ in slot $i$. Moving $a_i$ to a second slot $j$ and $b_i$ to a third slot $l$ gives the expression with $a_j$ and $b_l$ inserted in distinct slots. From there moving $a_j$ onto the slot $l$ gives the insertion of $a_l b_l$. Moving $b_l$ onto $j$ instead gives $b_j a_j$. Varying the distinct indices proves closure under products and commutation, by the injectivity in every slot. In symmetric coordinates, moving one operator between two slots and then permuting the unused slot shows that all three maps of a centroid triple agree. In detail, if the insertions of $u$ and $v$ in slots one and two agree, interchanging slots two and three gives agreement with insertion of $v$ in slot three as well. Permuting the latter equality of two insertions of $v$ gives agreement with insertion of $v$ in slot one. Hence $u=v$.

Even before knowing symmetric coordinates, the solution space for $u$ is a module under postcomposition by the second component of a centroid triple. This follows by moving that component to the unused third slot in the defining equation. In symmetric coordinates the equation is equality between insertions in slots two and one. Thus the solution space identifies with $C$, with precisely the regular module action. Transport of coordinates gives the regular-module assertion in arbitrary bases. Use \cite[Corollary 3]{CIK} to test module isomorphism and find a map when it exists. In a hidden regular identification the image of one is a generator, hence a unit. Solve also for the other pair. After identification the two equations enforce symmetry under the transpositions $(12)$ and $(13)$, which generate all permutations. On an arbitrary input the final checks of invertibility and symmetry rule out any spurious choices.

Every comparison in these coordinates has the form
\[
 P_1=h,\qquad P_2=ha,\qquad P_3=hb,\qquad
 a,b\in C_0^\times,\qquad h C_0h^{-1}=C_1 .
\]
Indeed conjugation carries the triple centroids to one another, and $P_i P_1^{-1}$ for $i=2,3$ belongs to the target solution space just computed, by transporting the identity map. Put $c=ab$, $J=hc$. By moving operators we have
\[
 B_0(v,w)=B_1(hv,Jw),\qquad
 B_0(cv,w)=B_0(v,c^2w).
 \tag{B3}
\]
All $U_j$ are $C$-stable by the second identity for each centroid element. The first gives $hU_j=U'_j$ and $JU_j=U'_j$ by induction, with primes denoting the target. It also gives $JR=R'$. In particular $b_j$ is intrinsic.

The right kernel need not be assumed stable under the entire centroid. We may \textbf{require} $hR=R'$ as well without changing any attainable product. Precompose the slots with $c,c^{-1},1$ respectively. This keeps the product and the comparison and replaces $h$ by $J$ and $c$ by $c^{-2}$. In particular the new $c$ is a square, and centroid squares preserve $R$ by (B3). We now impose this extra subspace constraint. All induced maps on the subquotients in (B2) are then defined, for both $h$ and $J$.

Use named linear and bilinear arrows as in Proposition~\ref{pr:pack}. We can include $J$ in this system. Name the first symmetry solution space as a subspace of maps, giving $u\mapsto P_2uP_1^{-1}$. Evaluate it on the third slot by $(u,z)\mapsto uz$ into a new copy of $V$ in symmetric coordinates. This forces $J$ there by taking $u=1$, and is compatible for all $u$ by commutativity. Subquotient maps are forced by inclusions and quotient arrows. Thus all constraints here can be added to one ordinary system.

\subsection{The product formula}

Choose bases for the flag quotients $Q,X_j$ on each side and within $X_j$ use bases adapted to $E_j$. Write $P(Y)$ for the product
\[
 P(Y)=(\det h_Y)^2\det J_Y=(\det h_Y)^3\det c_Y
\]
on any of the indicated subquotients. Let $\rho_j$ be the source determinant of the matrix of (B2) divided by the corresponding target determinant, and $\rho_Q$ the analogous ratio for $Q$. Empty determinants are one. Thus $P(Q)=\rho_Q$. By (B3) on (B2), writing $Z=X_j/E_j$,
\[
 \rho_j=(\det h_{X_{j+1}})^2\det J_Z,\qquad
 (\det c_{X_{j+1}})^2=(\det c_Z)^2 .
\]
Squaring is injective, so
\[
 P(X_j)=\rho_j^3\,P(E_j)\,P(X_{j+1})^{-2}.
\]
Set
\[
 s_j=1-2+4-\cdots+(-2)^{j-1}=\frac{1-(-2)^j}{3}.
\]
The desired product, in the original symmetric frames, equals
\[
 \prod_{i=1}^3\det P_i
 =\kappa\prod_j P(E_j)^{s_j},
 \qquad
 \kappa=\left(\frac{\det H_1}{\det H_0}\right)^3
         \rho_Q\prod_j\rho_j^{3s_j}.
 \tag{B4}
\]
Here $H_0,H_1$ are full adapted frames obtained by lifting the chosen quotient bases in flag order. Indeed block triangular determinants give the frame correction and $P(Q)\prod_jP(X_j)$. Substitute the recurrence above, using $s_j+2s_{j-1}=1$ with $s_0=0$. The constant $\kappa$ is computed as a ratio of a fixed quantity on each side. It multiplies under composition with the intermediate bases fixed.

For the indices in (B1), call them active, we can read $P(E_j)$ directly. Include all exterior powers of $E_j$ separately for the $h$ and $J$ actions and mark successive wedge products. This costs polynomial size because $2^{b_j}$ is polynomial. Their top lines force the determinants. Products, inverses, powers with binary exponents and known constants on lines are imposed by multiplication maps, a fixed unit and marked vectors. For all other indices, $M\mid 3s_j$ and
\[
 P(E_j)^{s_j}=(\det c_{E_j})^{s_j}\in \mu_3(K).
 \tag{B5}
\]
If $m$ is odd this contribution is one. For even $m$ we next handle these possible cube roots without restricting the number of centroid factors.

\subsection{Components meeting an active index}

Decompose $C$ into its local algebras $C_i$ with residue fields $K_i$, writing $f_i=[K_i:K]$. This and the field arithmetic below are deterministic polynomial time in characteristic two by \cite[Corollary 3 and Theorem 5]{CIK}, applied to regular modules for decomposition. The radical consists of nilpotents and is the kernel of any sufficiently high power of Frobenius, for example a power at least $\dim C$. Factoring a squarefree polynomial uses the decomposition of its quotient algebra.

The primitive idempotents give simultaneous direct summands of $F$. Moving an idempotent between slots proves vanishing on mixed triples, and the local summand has centroid $C_i$ by extension by zero. Every comparison matches these summands. The spaces defining $E_j$ respect this decomposition since idempotents are squares. Write $E_{ji}$ for the part on summand $i$. Its dimension is a multiple of $f_i$. Indeed the image of a sufficiently high iterate of Frobenius in $C_i$ is a coefficient field mapping isomorphically onto $K_i$, and acts on $E_{ji}$ since its elements are squares. For any $c$ preserving the right kernel,
\[
 \det c_{E_{ji}}=
 \operatorname{N}_{K_i/K}(\bar c_i)^{\dim E_{ji}/f_i},
 \tag{B6}
\]
because dividing by the lift of the residue leaves a unipotent operator.

Separate summands for which some active $E_{ji}$ is nonzero. Partition them by the first such $j$, and refine by the full list $(\dim E_{li}/f_i)_l$. Every comparison respects this partition. Within each part $I$, $\sum_{i\in I} f_i\le b_j$ is logarithmic. We explain how to read
\[
 \prod_{i\in I}\operatorname{N}_{K_i/K}(\bar c_i)
\]
as a multiplier on a line.

Include the centroid as named endomorphisms on the first slot, with induced comparison $\varphi(u)=huh^{-1}$. The two symmetry solution spaces have induced maps $u\mapsto\varphi(au)$ and $u\mapsto\varphi(bu)$. Each map matches the radicals and the chosen parts in the corresponding quotients, since multiplying by a unit preserves each such subspace. Mark these structures in the named system. On the quotient part $\prod_{i\in I} K_i$, use identical coordinate bases for the three occurrences on each side. The product of the last two determinants divided by the square of the first gives exactly the displayed norm product. This uses only exterior powers of logarithmic dimensional spaces. By (B6), the refinement ensures that the needed powers are common across the part, so all the factors (B5) on these summands can now be imposed. Formula (B4) supplies a single ordinary comparison for any prescribed product on this entire collection of summands.

\subsection{Components meeting no active index}

For each possible source-target pair of remaining summands, discard mismatched dimensions and filtration sizes. Enumerate three candidates $\gamma$ representing $C_i^\times/(C_i^\times)^3$. Indeed the subgroup of principal units is a finite two-group, so cubing there is bijective. In the residue field start with a primitive cube root of unity and repeatedly extract cube roots while possible. Each extraction triples the order. This takes polynomially many cubic factorizations, and the final element is a noncube. Use one, this element and its square lifted to the coefficient field.

By precomposing slots with $t,t^{-1},1$ for a source centroid unit $t$, we change $c$ to $ct^{-3}$ without changing the product. Thus it suffices to test each $c=\gamma$. These are ordinary simultaneous comparisons
\[
 F_1(hx,hy,h\gamma z)=F_0(x,y,z).
\]
The forward assertion follows by moving the centroid elements together, and a solution gives the independent maps $h,h,h\gamma$. Since $\gamma$ is a square, (B4) applies. The product on such an edge is exactly $\kappa z_e$ with
\[
 z_e=\prod_j(\det \gamma_{E_j})^{s_j}\in\mu_3(K),
\]
known before the ordinary comparison is decided. Use one edge $e$ per candidate, called feasible if its ordinary test holds.

Work in concatenated block frames with corresponding determinant corrections. A matching of all summands contributes no permutation sign in characteristic two. The product of the constants $\kappa$ is independent of the matching by the ratio formula. Thus we need to impose a total edge label in $\mu_3(K)$ on a matching of feasible edges. Here we recall the following matching argument to handle this by a single ordinary decision.

First include the ordinary comparison of these direct sums as an independent constraint, so a matching exists. Identify $\mu_3(K)$ additively with $\mathbb Z/3$. Introduce variables $u_e$ in this group with
\[
 \sum_{e\text{ from }i}u_e=1,\qquad
 \sum_{e\text{ to }l}u_e=1,\]
\[
 \sum_e z_e u_e=\text{requested total},\qquad
 u_e\ne0\ \Longrightarrow\ e\text{ feasible}.
\]
A matching gives such variables. For the converse, within an ordinary isomorphism type the label of a comparison is its determinant product divided by $\kappa$. Labels compose by (B4), since the constants compose. Choose comparisons from a model to each source and target block, of labels $x_i,y_l$. The feasible labels on that pair are exactly $y_l-x_i+H$ where $H$ is the subgroup of automorphism labels of the model. The displayed equations give the total within this type as $\sum_l y_l-\sum_i x_i$ modulo $H$. Every value in that coset is realized on any matching of this nonempty type by adjusting one edge. Thus the equations suffice.

For each variable use the coordinate algebra on $\mathbb Z/3$ with the cyclic shift marked. Its permitted maps translate primitive idempotents. Addition is forced by the triple relation $(r,s,r+s)$ and constants by marking corresponding idempotents. For an implication pack its ordinary edge test into a tensor pair $X,Y$. Attach to the variable on each side a direct sum with $X$ at zero and $Y$ at the two other positions. Mark the projection actions of the coordinate algebra on all slots. A nonzero translation then extends exactly when the test succeeds, and the zero translation always extends.

\subsection{Assembly}

For even $m$ try the three possible totals for the collection meeting no active index. For each, impose its matching system and the complementary product on the other collection. Empty collections contribute one. A disjunction of ordinary systems is again a single ordinary comparison by the same cyclic construction. Use one translation variable for each alternative with sum one, requiring a nonzero translation to pass that alternative. Conjunctions use disjoint names. All systems are packed by Proposition~\ref{pr:pack}. The number of stages of packing is constant. All dimensions, numbers of terms and bit lengths of exponents are polynomial. For odd $m$ the direct use of (B4) already suffices.

Finally if $\gcd(n,M)=1$, slot scalings with product one correct any determinant triple to any other of the same product. Indeed the $n$-th power map is an automorphism of $K^\times$, so the unique $n$-th roots of the three required ratios multiply to one. This proves the theorem.

\subsection{A variant for fields of polynomial cardinality}

If $|K|\le N^B$ for a fixed $B$, condition (B1) may instead be tested separately on each local centroid summand, always using the original length $N$. Indeed the proof up to this point provides an ordinary comparison for each candidate pair of summands and each prescribed determinant product. Use these tests as edges labeled by the product itself, now in $K^\times$. All elements and their exponents relative to a generator may be listed by exhaustive field arithmetic in the polynomial bound. Apply the matching construction above with $\mathbb Z/M$ in place of $\mathbb Z/3$, without the normalization by $\kappa$. The proof uses only composition of labels, addition and the independent ordinary constraint, and works unchanged for composite $M>1$. For $M=1$ ordinary comparison already suffices. Thus this variant still uses just one ordinary comparison over the given field.

\subsection{Prime sides with linear corank}

For every fixed binary field there is a linear-side reduction of graph isomorphism to this domain, with prime side coprime to $M$, scalar centroid over every extension and corank proportional to the side.

For equal positive vertex counts, make the graph connected and of even order by adding one universal vertex for odd original order and two for even original order. Isomorphism is preserved and reflected since universal vertices may be interchanged. Give every vertex one label coordinate and add a label for a distinguished symbol $*$. Thus the enlarged graph is connected, has at least two vertices and each vertex is incident with an edge. Write $a_i$ for the label basis vectors.

Put $l=2m$ and $d_0=6l$. For each label give it an auxiliary space $W_i$ with six chains of length $l$, in three pairs. At $*$ add an even positive number of singleton coordinates in pairs. Take the least such padding giving an odd prime total dimension larger than $M$. Bertrand's postulate gives linear side for fixed field, and trial division suffices. Pair partner chains coordinatewise and pair the singleton coordinates as indicated, obtaining a symplectic form $\omega_i$ on $W_i$.

Use a symmetric tensor with the following entries and their permutations, zero elsewhere.

\begin{enumerate}
\item Put one on the diagonal of each label and each singleton. On each chain $v_1,\ldots,v_l$ put one at $(v_j,v_j,v_{j+1})$ for $1\le j<l$.
\item Put $F(a_i,x,y)=\omega_i(x,y)$ for $x,y\in W_i$.
\item Put one at $(a_*,a_i,a_j)$ on every edge $\{i,j\}$.
\end{enumerate}
The partial diagonal is the direct sum of identity blocks and the indicated nilpotent blocks of length $l$, so (B1) holds and every chain contributes one to the corank. The tensor is concise. A zero contraction tested on corresponding positions of partner chains forces every label coefficient zero. Then testing against $a_i,W_i$ kills the component in $W_i$.

To see that every movable operator $P$ is scalar, take $x\in W_i$ and $k\ne i$. Testing $Px$ against $a_k,W_k$ and moving $P$ to the last slot shows that $Px$ has no $W_k$ component. Testing against $W_k,W_k$ then rules out an $a_k$ component. To rule out the $a_i$ component take $x$ a basis vector, and test against paired basis vectors $y,z$ from a different pair of chains of $W_i$. The only contribution to $F(Px,y,z)$ is that label coefficient, whereas $F(x,Py,z)=0$. This works also for $x$ a singleton. Thus $P$ preserves every $W_i$. Testing $F(Pa_i,a_k,W_k)$ for every $k$ kills all auxiliary parts of $Pa_i$. Testing against two copies of $W_k$ now makes $Pa_i$ a multiple of $a_i$ and forces that same scalar on $W_i$. Edge triples force a common scalar.

Independent comparisons thus give simultaneous similitudes. Every auxiliary basis vector has contraction rank at most five, with at most three coming from its own chain and two from its pairing with the label. A nonzero label coefficient gives rank at least $3l\ge6$ by restricting rows and columns to opposite halves of its three chain pairs. Thus $W=\bigoplus_i W_i$ is recovered as the span of the vectors of contraction rank at most five. The label space is the intersection of the left and right perpendiculars of $W$ under the partial diagonal, since a chain of length at least two has disjoint left and right kernels. For label combinations the contraction restricted to $W$ has rank the sum of the dimensions of the indicated $W_i$. The minimum positive rank recovers the individual vertex axes. Their contractions have common radical $W_*$ inside $W$. To recover the remaining label axis, minimize rank among label combinations outside the vertex span. Exactly the nonzero multiples of $a_*$ attain this minimum, regardless of the padding. Edge triples now recover the enlarged graph. Conversely graph isomorphisms extend by permutations, of determinant one in characteristic two. Unequal sizes and empty graphs can be handled with fixed yes and no examples.

\subsection{Checks on the filtration and the multiplier}

We give some calculations that clarify why the congruence condition uses $(-2)^j$ and why a correction in the group of cube roots enters even when all dimensions in a layer are large.

On a single nilpotent chain of length $l$ write the basis as $v_1,\ldots,v_l$, with $B(v_i,v_{i+1})=1$ for $i<l$. The remaining basis values are zero. Suppose $c=1$ and $h$ preserves the form by $B(hx,hy)=B(x,y)$. For a diagonal $h$ put $h(v_1)=t v_1$. The pairing equations then read
\[
       h(v_i)=t^{(-2)^{i-1}}v_i,\qquad
       \det h=t^{s_l}.
\]
The contribution to the triple product is $t^{3s_l}$. Thus when $(-2)^l\equiv1$ modulo $M$ every such contribution is one. In the independent tensor problem a centroid factor changes this calculation. Equation (B5) bounds its contribution by a cube root, and the residue-field norm in (B6) explains how to read it. This computation concerns the pairing alone. A diagonal map of the pairing need not lift to the original symmetric tensor.

For example in $K=\kk_4$ every length is inactive since $-2\equiv1$ modulo three. For a totally alternating form the right kernel of the partial diagonal is the whole space and $b_1=n$. We have $s_1=1$, so the product formula retains $\det c$ even though $(\det h)^3=1$ automatically. The component procedure for inactive lengths therefore still has work to do. By contrast for $K=\kk_8$, $-2$ has order six modulo seven. Chains of lengths $6,12,\ldots$ need no multiplier and no bound on their multiplicities. These examples use only congruences in the scalar group.

At the other extreme, suppose $B$ is nonsingular. Then $Q=V$ and all $X_j$ vanish. In initial coordinates the formula becomes
\[
             \det P_1\det P_2\det P_3=\frac{\det B_0}{\det B_1}.
\]
This follows directly by taking determinants in the first identity of (B3). In particular two ordinary comparisons between these symmetric presentations cannot have different determinant products. It is important in this last assertion to specify the coordinates, since changing the three initial frames independently changes the product by their determinant ratio.

\section[Scope and complexity]{Complexity accounting and scope}\label{sec:end}

Polynomial size throughout is measured in the initial dense encoding, with fixed structural bounds such as $b,w$ in Theorem~\ref{th:first} and $A$ in Theorem~\ref{th:perp}. A supplied tuple, basis, parametrization or family of operators forms part of the input unless an intrinsic recovery argument has been given.

\paragraph{Number of calls.}
All the ordinary comparisons in an implication or disjunction are used as data for a larger comparison. No answer is requested while building the output. In the perpendicular argument, pair tests for summands use one packing, and the cyclic constraint and final disjunction require a bounded number of further packings. A polynomial blow-up composed a bounded number of times is polynomial. In the presentation argument a product of chart lists is used only between two layer calculations in the label filtration. No list of all simultaneous points on all layers is formed. The total number of block tests is at most $\dim X\dim Y$.

\paragraph{Supply of witnesses.}
In the polynomial-function method a valid tensor comparison forces the action on the spaces of functions and on the determinant lines. In the perpendicular method one may first replace a comparison by another with the same product so that both maps respect the right kernel. That argument establishes equivalence of product decisions. The component matching argument also preserves the requested total by appropriate choices of edge comparisons. Neither argument asserts that the enlarged instances count the original witnesses.

\paragraph{Parameter costs.}
An exterior power calculation on a layer of dimension $b_0$ uses a total of $2^{b_0}$ exterior coordinates. It is only used with $b_0$ logarithmic or smaller. The degree-$s$ symmetric power on $a$ variables has dimension $\binom{a+s-1}{a-1}$ for $a>0$. Its use in the Pfaffian argument is on bounded-dimensional restrictions. In the Veronese argument the count concerns the underlying variables, and the dimension of the resulting subspace of labels may grow. Binary exponents in line maps have linear bit cost in the exponents' descriptions. In particular the recurrence using the powers $(-2)^j$ does not require an exponential number of arrows.

\paragraph{Where the unrestricted question remains.}
Given a small ordered algebra for the entire tensor, the proof still needs a way of selecting tuples with controlled movement. The unmarked examples prove their own recognition statements using maximum deficiency or low-rank loci. For arbitrary tensors of prime side, neither those statements nor the hypotheses on polynomial parametrizations follow here from the side length. Some tests also need a formal nonvanishing condition, which can fail even on a concise tensor. The conclusions are sufficient conditions for single-instance comparison and leave the general question of \cite{Chen} open.

\paragraph{Provenance.}
A shorter informal version of the arguments was circulated publicly before preparation of this manuscript. The present text includes the mathematical constructions needed from those arguments. In particular, the point selection in Theorem~\ref{th:pfb} uses the preprint \cite{Matoya}. Theorem~\ref{th:pfa} and the explicit unmarked examples do not depend on that input.


\begin{thebibliography}{99}
\setlength{\itemsep}{.45em}
\bibitem{Asch}
M.~Aschenbrenner.
Ideal membership in polynomial rings over the integers.
\emph{J. Amer. Math. Soc.} \textbf{17} (2004), 407--441.
\arxiv{math/0305172}.

\bibitem{Berkowitz}
S.~J.~Berkowitz.
On computing the determinant in small parallel time using a small number of processors.
\emph{Inform. Process. Lett.} \textbf{18} (1984), 147--150.
\doilink{10.1016/0020-0190(84)90018-8}.

\bibitem{BMW}
P.~A.~Brooksbank, J.~Maglione and J.~B.~Wilson.
A fast isomorphism test for groups of genus 2.
\arxiv{1508.03033}.

\bibitem{CL}
M.~Chen and G.~Li, contributors.
Fixed-order tensor isomorphism over finite fields in $q^{O_d(m)}$ time via affine transport.
Preprint, \hex{2612.12053v1}.

\bibitem{Chen}
Z.~Chen, J.~A.~Grochow, Y.~Qiao, G.~Tang and C.~Zhang.
On the complexity of isomorphism problems for tensors, groups, and polynomials III: actions by classical groups.
\arxiv{2306.03135}.

\bibitem{Cheng}
R.~Cheng.
$q$-bic forms.
\arxiv{2301.09929}.

\bibitem{CIK}
A.~Chistov, G.~Ivanyos and M.~Karpinski.
\href{https://theory.cs.uni-bonn.de/marek/publications/85169-cs.pdf}{Polynomial time algorithms for modules over finite dimensional algebras}.
Report version, May 1997.

\bibitem{CS}
D.~C.~Cohen and A.~I.~Suciu.
Boundary manifolds of projective hypersurfaces.
\arxiv{math/0502506}.

\bibitem{DM}
H.~Derksen and V.~Makam.
Polynomial degree bounds for matrix semi-invariants.
\arxiv{1512.03393}.

\bibitem{DMQ}
H.~Derksen and V.~Makam.
Generating invariant rings of quivers in arbitrary characteristic.
\arxiv{1610.06617}.

\bibitem{FG}
M.~A.~Forbes and V.~Guruswami.
Dimension expanders via rank condensers.
\arxiv{1411.7455}.

\bibitem{FGS}
V.~Futorny, J.~A.~Grochow and V.~V.~Sergeichuk.
Wildness for tensors.
\arxiv{1810.09219}.

\bibitem{Dual}
D.~Ganz, contributor.
Characteristic-free tensor isomorphism completeness, exponent-four matrix 2-groups, field descent, determinant-one duality, unconditional orbit-count factoring, and Pauli stabilizer spectral geometry.
Preprint, \hex{2612.09300v1}.

\bibitem{Signed}
D.~Ganz, contributor.
Exact signed counting for tensor isomorphism over finite fields.
Preprint, \hex{2612.09926v1}.

\bibitem{Fixed}
D.~Ganz, contributor.
Tensor isomorphism over all finite extensions with a fixed number of slices.
Preprint, \hex{2612.11020v1}.

\bibitem{Maximum}
D.~Ganz, contributor.
Unique maximum certificates for finite-field tensor isomorphism.
Preprint, \hex{2612.12930v1}.

\bibitem{GQ}
J.~A.~Grochow and Y.~Qiao.
Isomorphism problems for tensors, groups, and cubic forms: completeness and reductions.
\arxiv{1907.00309}.

\bibitem{GQL}
J.~A.~Grochow and Y.~Qiao.
On the complexity of isomorphism problems for tensors, groups, and polynomials IV: linear-length reductions and their applications.
\arxiv{2306.16317}.

\bibitem{Hartshorne}
R.~Hartshorne.
\emph{Algebraic Geometry}.
Graduate Texts in Mathematics 52, Springer, 1977.
Chapter II, Sections 6--7.

\bibitem{Hermann}
G.~Hermann.
Die Frage der endlich vielen Schritte in der Theorie der Polynomideale.
\emph{Math. Ann.} \textbf{95} (1926), 736--788.

\bibitem{HLYZ}
H.-L.~Huang, H.~Lu, Y.~Ye and C.~Zhang.
Diagonalizable higher degree forms and symmetric tensors.
\arxiv{2003.08041}.

\bibitem{Iv}
G.~Ivanyos.
\href{https://real-d.mtak.hu/260/1/Ivanyos_Gabor-dr.pdf}{Classical and quantum algorithms for algebraic problems}.
Doctoral thesis, Hungarian Academy of Sciences, 2007.

\bibitem{IKS}
G.~Ivanyos, M.~Karpinski and N.~Saxena.
Deterministic polynomial time algorithms for matrix completion problems.
\arxiv{0907.0774}.

\bibitem{IQ}
G.~Ivanyos and Y.~Qiao.
Algorithms based on $*$-algebras, and their applications to isomorphism of polynomials with one secret, group isomorphism, and polynomial identity testing.
\arxiv{1708.03495}.

\bibitem{IQS}
G.~Ivanyos, Y.~Qiao and K.~V.~Subrahmanyam.
Constructive noncommutative rank computation is in deterministic polynomial time.
\arxiv{1512.03531}.

\bibitem{Knuth}
D.~E.~Knuth.
Overlapping Pfaffians.
\arxiv{math/9503234}.

\bibitem{Lam}
T.~Y.~Lam.
\emph{A First Course in Noncommutative Rings}.
Second edition, Graduate Texts in Mathematics 131, Springer, 2001.

\bibitem{Average}
T.~Li, Y.~Li, Y.~Qiao, D.~Tao and Y.~Wang.
On the average-case complexity landscape for Tensor-Isomorphism-complete problems over finite fields.
\arxiv{2604.00591}.

\bibitem{LN}
R.~Lidl and H.~Niederreiter.
\emph{Finite Fields}.
Second edition, Encyclopedia of Mathematics and its Applications 20,
Cambridge University Press, 1997.

\bibitem{Matoya}
K.~Matoya, contributor.
Deterministic identity testing for fixed sums of determinants with bounded coefficient rank.
Preprint, \hex{2612.13433v2}.

\bibitem{QZ}
Y.~Qiao and C.~Zhang.
Testing isomorphism of finite groups in time polynomial in the group order.
\arxiv{2612.33273}.

\bibitem{Ronyai}
L.~R\'onyai.
Computing the structure of finite algebras.
\emph{J. Symbolic Comput.} \textbf{9} (1990), 355--373.
\doilink{10.1016/S0747-7171(08)80017-X}.

\bibitem{Suciu}
A.~I.~Suciu.
Poincar\'e duality and resonance varieties.
\arxiv{1809.01801}.

\bibitem{Suciu3}
A.~I.~Suciu.
Cohomology jump loci of 3-manifolds.
\arxiv{1901.01419}.
\end{thebibliography}
\end{document}